\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.1cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor,multicol}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,
hyperfootnotes=false,pdfauthor={Ziming Wang},
pdftitle={Sharp maximal bounds for Riemann sums along divisors of a chain}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\law}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\cN}{\mathcal N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\om}{\omega}
\newcommand{\ba}{\beta}
\newcommand{\hc}{h_{\rm chain}}
\newcommand{\hb}{h_{\rm block}}
\newcommand{\Dr}{\mathcal D_r}
\title{\bfseries\Large Sharp maximal bounds for Riemann sums along divisors of a chain}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\skip\footins=14pt plus 1pt minus 1pt
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
For a divisibility chain $B_k\to\infty$ we determine the optimal Orlicz class for
almost everywhere convergence of Riemann sums over all $n\mid B_k$ for which $B_k/n$
has at most $r$ distinct prime factors. When infinitely many primes occur, the endpoint
has growth $t(\log t)^r/(\log\log t)^{r-\ell}$, where $\ell$ is the largest number,
up to $r$, of prime exponents that can be arbitrarily large simultaneously.
We also determine the growth of the $L^p$ maximal norm as $p$ decreases to one.
For products of pairwise coprime integers we treat substitution of divisors for entire
factors. Restricting omissions to graph edges or paths in trees gives fractional powers
and iterated logarithms.
\end{minipage}
\end{center}
\begingroup
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{2pt}\@dottedtocline{1}{0pt}{1.6em}{\bfseries #1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{0.55em}{1.9em}}
\renewcommand*{\tableofcontents}{\section*{\contentsname}%
\begin{multicols}{2}\@starttoc{toc}\end{multicols}}
\makeatother
\setlength{\columnsep}{1.8em}
\setlength{\multicolsep}{4pt}
\fontsize{9.5}{13.1}\selectfont
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}

For a nonempty set $\cD$ of positive integers, consider the Riemann sums and their maximal
function on the circle $\T=\R/\Z$ with Haar probability,
$$
 R_n f(x)=\frac1n\sum_{j=0}^{n-1} f(x+j/n),\quad
 M_{\cD}f(x)=\sup_{n\in\cD}R_n|f|(x).
$$
The multiplier of $R_n$ at frequency $l\in\Z$ is $\ind_{\{n\mid l\}}$.
Thus $R_mR_n=R_{\operatorname{lcm}(m,n)}$. Bourgain \cite[(1.18)]{Bo} asked for
general conditions on a sequence of Fourier multipliers that imply an $L^2$ maximal
inequality, with particular emphasis on Fourier transforms of probability measures
on $\T$. We consider the uniform measures on finite subgroups. Even in this class
the arithmetic arrangement of the denominators affects the size of the maximum.

Jessen \cite{Je} proved weak type $(1,1)$ and almost everywhere convergence to the integral on
$L^1$ along a divisibility chain $B_k\mid B_{k+1}$. Dubins and Pitman \cite{DP} obtained
convergence on $L(\log L)^{d-1}$ for a set contained in the family of least common
multiples formed by choosing one element from each of $d$ such chains. In the opposite
direction, Rudin \cite{Ru} obtained divergence on bounded functions if $\cD$ contains arbitrarily
large finite subsets in which no member divides the least common multiple of the others.
See \cite[Theorems A--C]{Ka} for these statements. Akcoglu et al.~\cite{AB}
proved strong sweeping out under Rudin's condition.

Consider the products of the first $k$ primes with one prime omitted.
This family cannot be covered by the Dubins--Pitman construction with fixed $d$.
Indeed, assign to each prime its vector of first entry times in the $d$ chains,
using $\infty$ for nonentry. Passing successively to infinite nondecreasing
subsequences in each coordinate yields two primes $p_i,p_j$, $i<j$, with
the first vector at most the second coordinatewise. Every least common multiple
containing $p_j$ must then contain $p_i$. Omitting $p_i$ from the first $j$ primes
contradicts this implication. Bugeaud and Weber \cite{BW} studied this
example under an additional condition on the Fourier coefficients, as discussed in
\cite[pp.~523--524]{Ka}.
Karagulyan \cite[Theorems 2 and 3]{Ka} proved the weak estimate and almost
everywhere convergence with Orlicz growth $t\log t/\log\log t$ at infinity.
His Theorem~3 gives everywhere divergence for smaller growth in the little-$o$ sense.
For the full set of products of powers of $d$ fixed primes, his Theorem~1 gives the
corresponding little-$o$ result below $t(\log t)^{d-1}$. For this full family
he also identified the worst distribution of the maximal function on an Orlicz
unit ball with that for dyadic rectangles in dimension $d$ \cite{Ka2}.

The one-omission upper bound transfers to arbitrary pairwise coprime factors.
In a finite product model, omitting a factor fixes one coordinate in addition to
the tail beyond $k$. Approximate each of the finitely many uniform coordinate
laws by grouping residues of a sufficiently large prime into nearly equal classes.
Use consecutive primes far out in the sequence and ignore the preceding primes.
An omission among these ignored primes also realizes the average with no omissions.
For a function on the original finite product, the finitely many conditional
averages of the lifted function converge on each cell to the original averages.
Every strict level inequality persists for sufficiently accurate approximations,
and the cell probabilities converge. Karagulyan's inequality therefore passes
to the limit. Section~\ref{sec:arithmetic} gives the product representation used here.
With several omissions, the retained coordinates can recur in different combinations.
For divisor substitutions, one also has to account for the number of different
averages available at a repeated coordinate.

Our first question concerns a chain in which a prime can divide any number of successive
quotients. How much integrability is needed if one may lower the exponents of up to
$r$ primes at each stage? For finitely many primes, fixing the exceptional set gives
a family in at most $r+1$ chains. One chain comes from the unchanged part and
one from each exceptional prime. The number of such families can grow with the
number of primes. When infinitely many primes occur, an estimate uniform in the
number of coordinates is essential. The exponents that can grow simultaneously
then determine which powers of the logarithm can be reduced.

\subsection{Main results}

Write $\om(n)$ for the number of distinct prime factors, with $\om(1)=0$.
We say that $\cD$ has the \emph{strong sweeping out property} if for every
$\varepsilon>0$ there is a measurable set $E\subset\T$, $0<|E|<\varepsilon$, such that
$$
 \limsup_{\substack{n\to\infty\\ n\in\cD}}R_n\ind_E=1,\quad
 \liminf_{\substack{n\to\infty\\ n\in\cD}}R_n\ind_E=0
 \quad\text{almost everywhere}.
$$

Let $\log_j$ denote the $j$-fold iterated natural logarithm and set
$\ba_1(q)=\max\{1,q/\log(e+q)\}$ for $q\ge1$. For $j\ge2$ set
$\ba_j(q)=q/\log_j q$ for large $q$. Fix a threshold, depending
only on $j$, beyond which this ratio is increasing and at least one, and extend it
constantly down to $q=1$. For a product $B$ of nonnegative powers of $q$ and the
$\ba_j(q)$, define
$$
 \Phi_B(t)=\int_0^t B(\log(e+u))\,du\sim tB(\log(e+t)),\quad t\ge0.
$$
The comparison follows by integrating over $[t/2,t]$ and using monotonicity
and doubling of $B$. A finite Young function is a finite, nondecreasing convex
function on $[0,\infty)$ vanishing at zero and tending to infinity. We use
$L^\Psi$ for the functions $f$ such that $\int_\T\Psi(|f|/c)<\infty$ for some $c>0$.

With $p'=p/(p-1)$ we seek bounds of the form
\begin{align}
 |\{M_{\cD} f>\lambda\}|&\lesssim \int_\T \Phi_B(|f|/\lambda),\quad \lambda>0,
 \label{eq:weak}\\
 \|M_{\cD}\|_{p\to p}&\lesssim p'B(p'),\quad 1<p\le2. \label{eq:strong}
\end{align}
For unbounded $\cD$ the first estimate implies $R_n f\to\int_\T f$ almost
everywhere as $n\to\infty$ through $\cD$ for every $f\in L^{\Phi_B}$. We call these bounds \emph{sharp} if the
reverse of \eqref{eq:strong} holds up to a constant and, for every finite Young
function $\Psi$,
\begin{equation}\label{fail}
\begin{aligned}
 \liminf_{t\to\infty}\frac{\Psi(t)}{\Phi_B(t)}=0
 \quad\Longrightarrow\quad&
 \text{there is } f\ge0 \text{ with }\int_\T\Psi(f)<\infty\\
 &\text{and }\limsup_{\substack{n\in\cD\\ n\to\infty}} R_n f=\infty
 \quad\text{almost everywhere}.
\end{aligned}
\end{equation}

If the lower limit in \eqref{fail} is positive, then $L^\Psi\subseteq L^{\Phi_B}$ by
comparison at infinity. Thus the divergence criterion determines exactly which
Orlicz spaces have convergence for every function.

\begin{theorem}\label{th:main}
Let $(B_k)$ be a chain of positive integers, $B_k\mid B_{k+1}$, with $B_k\to\infty$.
For an integer $r\ge0$ allow all the denominators
$$
 \Dr=\bigcup_{k\ge1}\{n:n\mid B_k,\ \om(B_k/n)\le r\}.
$$
Let $d$ be the total number of primes in the chain. Arrange the exponents of $B_k$
in decreasing order $e_{k,1}\ge e_{k,2}\ge\cdots$, padding with zeros. Define
$$
 \hc=\#\{j:\sup_k e_{k,j}=\infty\},\quad \ell=\min(r,\hc).
$$
Then \eqref{eq:weak} and \eqref{eq:strong} hold for $\Dr$ and are sharp with
\begin{equation}\label{eq:profile}
 B(q)=
 \begin{cases}
 q^{\min(r,\hc-1)},&d<\infty,\\
 q^\ell\ba_1(q)^{r-\ell},&d=\infty .
 \end{cases}
\end{equation}
The constants may depend on $r$ and the chain. If $\hc\ge r+1$, they can be taken
to depend only on $r$.
\end{theorem}

Both $d$ and $\hc$ may be infinite. If $h=\hc<\infty$, at most $h$ distinct primes
ever have exponents greater than $E=\sup_k e_{k,h+1}$. Indeed, once a prime passes
this threshold, it stays above it. If $h>0$, the unboundedness of $e_{k,h}$ forces
exactly $h$ such primes and all their exponents are unbounded.
When $d<\infty$, we have $\hc\ge1$ since $B_k\to\infty$. In particular $B=1$
for $d<\infty$ and $\hc=1$, and also for $r=0$ on any chain. In these cases the
premise of \eqref{fail} is impossible, since $\Psi(t)/t$ is nondecreasing and
eventually positive.

For a fixed value of $\hc$, the presence of infinitely many further primes
can change the endpoint, even if their exponents are bounded.
For example, let $p_i$ be the successive primes and take $r=2$. Then
$$
\begin{array}{c|c}
 B_k&\Phi_B(t)\ \text{up to equivalence at infinity}\\ \hline
 p_1\cdots p_k & t(\log t/\log\log t)^2\\
 p_1^k p_2\cdots p_k & t(\log t)^2/\log\log t\\
 (p_1\cdots p_k)^k & t(\log t)^2
\end{array}
$$
The third line also holds for $\prod_{i=1}^k p_i^i$. In this example
$\hc=\infty$ although no fixed prime has unbounded exponent.

We next distinguish a uniform norm estimate from the endpoint for a varying
allowance. For nonnegative integers $r_k$ set
$$
 \cD(\mathbf r)=\bigcup_{k\ge1}\{n:n\mid B_k,\ \om(B_k/n)\le r_k\},
 \quad r_*=\limsup_k\min\{r_k,\om(B_k)\}.
$$

\begin{corollary}\label{cor:var}
If $B_k\to\infty$ along the chain and $r_*<\infty$, the conclusions of
Theorem~\ref{th:main} hold for $\cD(\mathbf r)$ with $r_*$ in place of $r$,
with constants allowed to depend on the chain and the sequence of allowances.
If $r_*=\infty$, the family has the strong sweeping out property.
\end{corollary}

\begin{theorem}\label{th:chain}
For any chain $B_k\mid B_{k+1}$, including an eventually constant one, the maximal
operator for $\cD(\mathbf r)$ is bounded on some $L^p$, $1<p<\infty$, if and only if
\begin{equation}\label{eq:var}
 r=\sup_k\min\{r_k,\om(B_k)\}<\infty .
\end{equation}
In this case $\|M_{\cD(\mathbf r)}\|_{p\to p}\le C_{p,r}$ for every $1<p<\infty$,
with $C_{2,r}=2\cdot5^r$ admissible. Otherwise $\cD(\mathbf r)$ has the strong
sweeping out property.
\end{theorem}

For instance, if $B_k=(p_1\cdots p_k)^k$ for successive primes $p_i$, one may
lower the exponents at any $r$ primes independently to any values between $0$ and $k$.
A prime may occur in the successive quotients of the chain arbitrarily often.
For a prescribed sequence $(n_k)$, a sufficient condition for $L^p$ boundedness,
$1<p<\infty$, is
$\sup_k\om(\operatorname{lcm}(n_1,\ldots,n_k)/n_k)<\infty$.
Indeed $B_k=\operatorname{lcm}(n_1,\ldots,n_k)$ forms a chain, $n_k\mid B_k$,
and the bound controls the number of distinct prime divisors of $B_k/n_k$.
Necessity in Theorem~\ref{th:chain} and the sharpness statements above use the
availability of all indicated divisors. The upper bounds apply to arbitrary
subfamilies. For example, taking only $n=B_k$ gives Jessen's theorem regardless
of the allowance.

For the second problem fix pairwise coprime integers $b_i\ge2$, in any order.
Write $[k]=\{1,\ldots,k\}$. With $T\subseteq[k]$ we associate the denominators
\begin{equation}\label{eq:blocks}
 n(k,T,d)=\prod_{i\in[k]\setminus T}b_i\prod_{i\in T}d_i,\quad d_i\mid b_i,
 \quad n(k,T)=\prod_{i\in[k]\setminus T}b_i.
\end{equation}
A single substitution here may change several prime exponents in a block $b_i$.
An omission amounts to taking $d_i=1$ throughout $T$. We denote by $\cN_r$
the family of all $n(k,T,d)$ with $|T|\le r$. For a collection $\cA$ of finite
subsets of the positive integers write
\begin{equation}\label{den}
 \cD(\cA)=\{n(k,T): k\ge1,\ T\in\cA,\ T\subseteq[k]\}.
\end{equation}

\begin{theorem}\label{th:blocks}
Fix an integer $r\ge1$. If $D=\sup_i\om(b_i)$ is infinite, $\cN_r$ has the strong sweeping
out property. Otherwise arrange the exponents of the prime factors of $b_i$ as
$f_{i,1}\ge f_{i,2}\ge\cdots$, padding with zeros. Set
$$
 \hb=\#\{j:\sup_i f_{i,j}=\infty\}.
$$
Then \eqref{eq:weak} and \eqref{eq:strong} hold for $\cN_r$ and are sharp with
$$
 B(q)=
 \begin{cases}
 \ba_1(q)^r,& \hb=0,\\
 q^{r\hb},&\hb\ge1 .
 \end{cases}
$$
The constants depend only on $r,D$ and $\sup_i f_{i,\hb+1}$. The lower bounds and
\eqref{fail} hold even for exactly $r$ proper substitutions $d_i<b_i$.
\end{theorem}

The sequences $b_i=p_i^M$ with $M\ge1$ fixed, $b_i=p_i^i$ and
$b_i=(p_{2i-1}p_{2i})^i$ give $\hb=0,1,2$, respectively.
For $B_k=\prod_{i\le k}b_i$ in the last example, $\hc=\infty$.
With $r=1$, changing one prime gives $B(q)=q$, whereas replacing a whole
block by a divisor gives $B(q)=q^2$.
If we only omit whole factors, all restrictions on $\om(b_i)$ disappear.

\begin{theorem}\label{all}
For $\cA=\{T:|T|\le r\}$ with an integer $r\ge1$, the bounds \eqref{eq:weak} and
\eqref{eq:strong} hold for $\cD(\cA)$ with $B=\ba_1^r$ and constants depending
only on $r$. They are sharp even for $|T|=r$.
\end{theorem}

\begin{theorem}\label{trees}
Consider $a\ge1$ rooted trees of finite heights $h_1,\ldots,h_a\ge1$.
Give their nonroot vertices distinct positive integer labels across all trees.
Let $\cA$ consist of all sets formed by taking the labels on one path starting at
the root in each tree, allowing paths of length zero. Then \eqref{eq:weak} and \eqref{eq:strong}
hold for $\cD(\cA)$ with $B=\prod_{j=1}^a\ba_{h_j}$ and constants depending only
on the heights. If for every $m$ each tree contains a complete $m$-ary subtree
of its full height starting at its root, the bounds are sharp even when every
path must have full length.
\end{theorem}

The labels need not increase along a path. All the trees share the
same prefix endpoint $k$ in \eqref{den}.

\begin{theorem}\label{graph}
Let $\cA$ consist of all edges of a simple graph $G$ on the positive integers with
infinitely many edges. Denote by $e_G(n)$ the maximum number of edges induced by
at most $n$ vertices.
\begin{enumerate}
\item If $e_G(n)\lesssim n^\alpha$ with $1<\alpha\le2$, the bounds
\eqref{eq:weak} and \eqref{eq:strong} hold for $\cD(\cA)$ with $B=\ba_1^\alpha$.
They are sharp if $e_G(n)\sim n^\alpha$ for large $n$. Every such exponent occurs.
\item If $e_G(n)\lesssim n$, the bounds are sharp with $B=\ba_2$ when the degrees
remain unbounded after deletion of any finite vertex set, and with $B=\ba_1$
otherwise.
\end{enumerate}
Both conclusions persist if one also allows any sets of size at most one.
\end{theorem}

For example, the two linear-growth cases give the respective endpoints
$t\log t/\log_3 t$ and $t\log t/\log_2 t$ at infinity. We do not determine the sharp estimates
for general intermediate growth laws of $e_G$.

A denominator dividing $B_k$ with a few exponents changed permits
a few coordinates to see more digits than the rest. Such extra
information at one time may be part of the ordinary history at
the next. We first control sums of nonnegative functions, each
of which uses one full coordinate in addition to the current
history. We allow a conditional average onto any prescribed
refinement in that coordinate. To compare the moments before and
after averaging, we optimize separately over possible future
allocations on each current atom. The product of the resulting
quantities, with an exponential correction, is a supermartingale.
Grouping the exceptional coordinates by colours then gives
a moment bound for simultaneous refinements. A selection of
superlevel atoms yields \eqref{eq:weak}. To see sharpness we
use independent digit tests on the original chain, including
one chain of digits controlled by the common time.

\subsection{Organization}

Section~\ref{sec:product} proves a dimension-free product inequality for positive
operators. Section~\ref{sec:arithmetic} gives the arithmetic representation, proves
Theorem~\ref{th:chain} and deduces Corollary~\ref{cor:var} from the fixed allowance case.
Section~\ref{sec:one} develops the moment estimate for conditional expectations.
Section~\ref{sec:chain} proves Theorem~\ref{th:main}, including the sharp examples on
each given chain. In Section~\ref{sec:select} we decouple exceptional coordinates to
count the possible repetitions of omitted indices. Section~\ref{sec:sharp} treats
the lower bounds for coprime blocks and the estimates for trees.
Section~\ref{sec:graph} treats edge restrictions. Appendix~\ref{app} proves the
two martingale inequalities used in the product and decoupling arguments.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We write $A\lesssim B$ for $A\le CB$ and $A\sim B$ for the two opposite
inequalities. The notation $A=(1+o(1))B$ specifies asymptotic equality.
\item Constants are independent of finite truncations, atom sizes and the sequence
of coprime factors, subject to the parameters indicated in the theorems. In
Theorem~\ref{graph} they may depend on the graph and on $\alpha$.
\item On finite probability spaces $\law$ denotes probability, $\E$ expectation and
$\ind_E$ the indicator of $E$. We use $|E|$ for measure or cardinality according
to context. Empty products are one, and maxima over empty families are zero.
\end{itemize}

\section{A product maximal inequality}\label{sec:product}
\subsection{Setup}
Let $X=\prod_{i=1}^N X_i$ be a product of finite probability spaces
with all points of positive mass. For $t$ in a finite ordered set
let $\cF_i(t)$ be decreasing sigma fields on $X_i$. Write $R_i(t)$
for the corresponding conditional expectation in coordinate $i$.
For each $i,t$ let $Q_i(t,a)$ range over a finite family of positive linear
operators acting on that coordinate. Include $R_i(t)$ itself and assume
\begin{equation}\label{eq:refine}
       Q_i(t,a)R_i(t)=R_i(t).
\end{equation}
In particular $Q_i(t,a)1=1$. A typical choice is conditional expectation onto
a field containing $\cF_i(t)$. Refinements at different times need not be nested.
Write
$$
 R^A(t)=\prod_{i\notin A}R_i(t),\quad
 L_i g=\max_{t,a}Q_i(t,a)|g|,\quad
 K_i=\|L_i\|_{L^p(X_i)\to L^p(X_i)}.
$$
The norm $K_i$ involves all times. For $S\subseteq[N]$ and
$a=(a_i)_{i\in S}$, define
$$
 U_{S,t,a}=R^S(t)\prod_{i\in S}Q_i(t,a_i),\quad
 M_r^Q f=\max_{|S|\le r,\,t,a} U_{S,t,a}|f|.
$$
The choices at a fixed time are independent in the sense that
all combinations are allowed.

\begin{theorem}\label{th:product}
For $1<p<\infty$ and an integer $r\ge1$,
\begin{equation}\label{eq:local}
 \max_i K_i\le\|M_r^Q\|_{p\to p}\le
 C_{p,r}\max_{|S|\le r}\prod_{i\in S}K_i.
\end{equation}
In fact the maximum
$$
 \widetilde M_r f=\max_{|S|\le r,\,t,a}
        \left(\prod_{i\in S}K_i^{-1}\right)U_{S,t,a}|f|
$$
has norm bounded by a constant depending only on $p,r$, independently of
the number of coordinates, the lengths of the filtrations and the numbers
of local choices.
\end{theorem}

For the lower bound, take $f$ depending only on $X_i$ and use $S=\{i\}$.
The maximum over $t,a$ then gives $L_i f$ exactly.
We prove the normalized estimate by induction on $r$ for all
$1<p<\infty$ at once. The case $r=0$ is Doob's inequality in
reverse time. For the proof, extend the common list of times,
starting with all fields full and ending with all fields trivial.
Split each simultaneous change into single-coordinate changes.
Keep the original times for the maxima involving $Q$ and $K_i$.
Label the changes by $t=1,\ldots,L$, with $i(t)$ the coordinate
that changes at step $t$. If consecutive original times have the
same fields, keep a zero difference with any coordinate label.
Write $M_a^I$ for the maximum of
$R^A(t)|f|$ over all extended times and $|A|\le a$. This is the
case of the identity as the additional choice on each coordinate.
Its local norms at exponent $b>1$ are at most $1+b'$ by Doob's
inequality, including the original choice $R_i(t)$.

\subsection{The order in which factors disappear}
Decompose each $L^2(X_i)$ orthogonally into the constants and the
ranges of $R_i(t-1)-R_i(t)$ for $i(t)=i$. Take the tensor product
of these decompositions. To each component assign a word by
listing its nonconstant coordinates in increasing order of their
difference times. No coordinate occurs twice. Several components
can have the same word. For a word $\mathbf j$ of distinct indices
write $f_{\mathbf j}$ for the sum of the components of $f$ whose
words begin with $\mathbf j$, with $f_{\varnothing}=f$.
Let $f_{[S]}$ denote the sum of $f_{\mathbf j}$ over the permutations
of a set $S$. For fixed $s$ these sums over $|S|=s$ are orthogonal.

Two observations will be used. First, for each $S,t,a$ we have
\begin{equation}\label{eq:select}
 D_{S,t,a} f=D_{S,t,a} f_{[S]},\quad
 D_{S,t,a}=R^S(t)\prod_{i\in S}(Q_i(t,a_i)-R_i(t)).
\end{equation}
Indeed a factor in $S$ that is still in the range of $R_i(t)$
is killed by \eqref{eq:refine}. A factor outside $S$ that has
already disappeared is killed by $R^S(t)$. Here a difference at time
$\tau$ is fixed by $R_i(t)$ for $t<\tau$ and annihilated for $t\ge\tau$,
by nesting. So the coordinates
that disappeared up to and including time $t$ must be exactly $S$.
We need no simultaneous diagonalization of the choices $Q_i(t,a_i)$.

Second, if $A$ is the set of letters of $\mathbf j$ and $i\notin A$,
then
\begin{equation}\label{eq:next}
 f_{\mathbf j i}=\sum_{t:i(t)=i}
       (R^A(t-1)-R^A(t))f_{\mathbf j}.
\end{equation}
On a tensor component $R^A(t)$ acts by one until the first disappearance
outside $A$, and by zero from that time on. If there is no remaining
letter, every difference on the right is zero. This identity uses the chain of fields which retain
all information in $A$.

\subsection{A square function for initial words}
\begin{lemma}\label{lem:words}
Assume Theorem~\ref{th:product} at every order below $r$
and at all exponents in $(1,\infty)$. For $0\le s\le r$,
\begin{equation}\label{eq:square}
 \left\|\left(\sum_{|S|=s}|f_{[S]}|^2\right)^{1/2}\right\|_p
 \le C_{p,s}\|f\|_p .
\end{equation}
At $p=2$ the constant is one without the induction hypothesis.
\end{lemma}
\begin{proof}
For words of length $a<s$ form the operators
$$
 T_{\mathbf j}=\sum_t\epsilon_{\mathbf j,i(t)}
      (R^A(t-1)-R^A(t)),\quad |\epsilon_{\mathbf j,i}|=1,
$$
with real signs and $A$ as in \eqref{eq:next}. We show that
the diagonal operator $(g_{\mathbf j})\mapsto(T_{\mathbf j}g_{\mathbf j})$
is bounded on $L^p(\ell^2)$ with constant depending only on $p,a$.
By self-adjointness and the $L^2$ orthogonality it suffices to
prove the estimate at $q>2$.

Let $b=(q/2)'$ and $C=\|M_a^I\|_{b\to b}$. This constant is
bounded in terms of $a,q$ by induction. For $\rho>0$ with
$\|\rho\|_b=1$ define
$$
 w=\sum_{\nu=0}^\infty (2C)^{-\nu}(M_a^I)^\nu\rho .
$$
Then $w\ge\rho$, $\|w\|_b\le2$ and $M_a^I w\le 2Cw$.
Indeed the norm of the $\nu$th term is at most $2^{-\nu}$, and subadditivity
gives the pointwise estimate. After reversing time each filtration defining
$R^A(t)$ satisfies the hypothesis of Lemma~\ref{lem:weight} with $K=2C$.
Its terminal field is full. Each $T_{\mathbf j}$ acts by a scalar sign on
every difference at a given time. We therefore have
$$
 \int\rho\sum_{\mathbf j}|T_{\mathbf j}g_{\mathbf j}|^2
 \lesssim C^4\int w\sum_{\mathbf j}|g_{\mathbf j}|^2
 \le 2C^4\left\|\sum_{\mathbf j}|g_{\mathbf j}|^2\right\|_{q/2}.
$$
Taking the supremum over $\rho$ proves the diagonal bound, since positive
functions approximate nonnegative functions in $L^b$.
The sharper weighted estimate of \cite{TTV} would replace $C^4$ by $C^2$,
since $\langle w\rangle_I\langle w^{-1}\rangle_I\le2C$ on each atom $I$.
Here $\langle\cdot\rangle_I$ denotes the average on $I$.

Apply this bound at $p$ with $g_{\mathbf j}=f_{\mathbf j}$. Choose independent
signs indexed by $(\mathbf j,i)$, using the same sign each time coordinate $i$
changes for the given word. By \eqref{eq:next} the resulting vector has
components $\sum_{i\notin A}\epsilon_{\mathbf j,i}f_{\mathbf j i}$.
The expectation of its squared length $Y$ is $\sum_{\mathbf j,i}|f_{\mathbf j i}|^2$,
with the sum restricted to admissible extensions. In the fourth moment, each
sign index must occur an even number of times, so the three pairings and
Cauchy--Schwarz give $\E Y^2\le3(\E Y)^2$. Thus
$\law(Y\ge\E Y/2)\ge1/12$ by Cauchy--Schwarz. Integrating the resulting
lower bound for $\E Y^{p/2}$ gives
$$
 \left\|\left(\sum_{\mathbf j,i\notin A}|f_{\mathbf j i}|^2\right)^{1/2}\right\|_p
 \lesssim_{p,a}
 \left\|\left(\sum_{\mathbf j}|f_{\mathbf j}|^2\right)^{1/2}\right\|_p .
$$
In the left sum $A$ is the letter set of the corresponding word.
Iteration and Cauchy--Schwarz over at most $s!$ permutations
give \eqref{eq:square}.
\end{proof}

\subsection{The maximal inequality}
\begin{proof}[Proof of Theorem~\ref{th:product}]
Write $N_r=\|\widetilde M_r\|_{p\to p}$, finite in the fixed model.
Define
$$
 V_S g=\max_{t,a} R^S(t)\prod_{i\in S}
               K_i^{-1}(Q_i(t,a_i)+R_i(t))|g|.
$$
Expanding each $Q_i$ as $R_i+(Q_i-R_i)$, applying \eqref{eq:select}
and using $K_i\ge1$, we obtain for $f\ge0$
\begin{equation}\label{eq:expand}
 \widetilde M_r f\le
 \sum_{s=0}^r\binom rs\max_{|S|=s} V_S(f_{[S]}).
\end{equation}
For $|S|=s$ we have
\begin{equation}\label{eq:two}
 \|V_S g\|_p\le2^s p'\|g\|_p,\quad
 \max_{|S|=s}V_Sg\le 2^s\widetilde M_r g .
\end{equation}
For the first bound use positivity to take the chain maximum over
$R^S(t)$ first, and then apply the normalized one-coordinate
maxima successively. The second follows by expanding the product
and using that $R_i(t)$ itself is allowed.

If $p\ge2$, then
$$
 \left\|\max_{|S|=s} V_S(f_{[S]})\right\|_p^p
 \le (2^s p')^p\sum_{|S|=s}\|f_{[S]}\|_p^p
 \lesssim_{p,s}\|f\|_p^p
$$
by Lemma~\ref{lem:words} and the inclusion $\ell^2\subseteq\ell^p$.

Let $1<p<2$. For functions $g_S$, $|S|=s$, set
$H=(\sum_S|g_S|^2)^{1/2}$ and
$v_S=H(|g_S|/H)^{2/p}$, with value zero when $H=0$.
Then $(\sum_S v_S^p)^{1/p}=H$.
Since $|g_S|=v_S^{p/2}H^{1-p/2}$, H\"older applied to each positive kernel gives
$$
 V_Sg_S\le(V_S v_S)^{p/2}(V_S H)^{1-p/2}.
$$
Take the $\ell^2$ norm and then the $L^p$ norm. Using
\eqref{eq:two} gives
$$
 \|(V_S g_S)_S\|_{L^p(\ell^2)}
 \le \left(\sum_S\|V_S v_S\|_p^p\right)^{1/2}
              \left\|\max_S V_S H\right\|_p^{1-p/2}
 \le 2^s(p')^{p/2} N_r^{1-p/2}\|H\|_p .
$$
Apply this with $g_S=f_{[S]}$. Equations \eqref{eq:expand}
and \eqref{eq:square} yield $N_r\le C_{p,r} N_r^{1-p/2}$.
As $1\le N_r<\infty$, division gives $N_r^{p/2}\le C_{p,r}$,
which completes the induction. Removing the normalizations
gives \eqref{eq:local}.
\end{proof}

At $p=2$ we can also use \eqref{eq:expand} without the factors
$K_i^{-1}$ on either side. If $K_i\le2$, the unnormalized
$V_S$ has norm at most $2\cdot 4^s$ by the first argument in
\eqref{eq:two}. Orthogonality in \eqref{eq:square} gives the
bound $2\sum_{s=0}^r\binom rs4^s=2\cdot5^r$.

\section{Subgroup averages and prime factors}\label{sec:arithmetic}
\subsection{Finite products}
For any finite family of denominators dividing $A$ write
$x=(z+u)/A$, where $0\le z<A$ is an integer and $0\le u<1$.
If $A=\prod_i a_i$ with the $a_i$ pairwise coprime, the Chinese
remainder theorem identifies Haar probability with the product
of the laws of $u$ and the independent uniform residues
$X_i=z\bmod a_i$. For $n\mid A$, the orbit under addition of
$A/n$ to $z$ is a coset of a product of subgroups, of orders
$\gcd(n,a_i)$ in the respective coordinates. Indeed the projected order is $a_i/\gcd(a_i,A/n)=\gcd(n,a_i)$.
These orders multiply to $n$, the cardinality of the orbit.
Thus at fixed $u$ the average $R_n$ is the product
of the respective conditional expectations onto coset partitions.
Nested subgroups give decreasing fields as their orders increase
by divisibility.

For an initial product $A=\prod_{i\le N} b_i$, this gives in particular
\begin{equation}\label{cond}
 R_{n(k,T)} f=\E[f\mid u,X_{>k},X_T].
\end{equation}
Thus an omission keeps the corresponding variable fixed. We work with a fresh
finite representation at each truncation. Every test on the finite product
lifts to the circle by ignoring $u$.

\subsection{A common obstruction}

The sweeping out assertions in this section fall under the theorem of Akcoglu et al.\
\cite{AB} for Rudin's condition, as discussed in \cite{Ka}.
We give a direct proof for the special configuration we use.

\begin{lemma}\label{lem:private}
Suppose that for arbitrarily large $h$ there are integers $A,c_1,\ldots,c_h$
with the $c_i\mid A$ pairwise coprime, $c_i\ge h$, and denominators
$n_i\in\cD$ dividing $A$ such that $c_i\mid n_i$ and
$\gcd(c_i,n_j)=1$ for $j\ne i$. Suppose also that each $c_i$ is coprime to
$A/\prod_j c_j$. Then $\cD$ has the strong sweeping out property.
\end{lemma}
\begin{proof}
Fix $\epsilon>0$, $0<\eta,\sigma<1/4$ and a lower bound $M_0$ for the denominators.
Take $h>\max(M_0,2/\eta)$. On the residue modulo $c_i$ choose an event
of probability $v_i=\lfloor c_i(1-\eta)\rfloor/c_i\in[1-2\eta,1-\eta]$.
Let $C$ be the intersection of these events. Among the $h$ coordinates
used by $C$, $R_{n_i}$ averages only the $i$th. Where just that event fails,
$R_{n_i}\ind_C=v_i$. The region with exactly one failure has measure
$b=|C|\sum_i(1-v_i)/v_i\ge h\eta|C|$.

Take the union $A_*$ of $\lceil b^{-1}\log(2/\sigma)\rceil$ independent
uniform translates of $C$. Its measure is at most
$(1+\log(2/\sigma))/(h\eta)$. By averaging, the translations can be
fixed so that $M_{\mathcal N}\ind_{A_*}\ge1-2\eta$ except on a set of measure
at most $\sigma$, where $\mathcal N=\{n_i:1\le i\le h\}$.
Indeed the probability of missing every translate of the success region at
a given point is at most $\sigma/2$. The input measure can be made arbitrarily
small by increasing $h$, ruling out weak type $(p,p)$ for every finite $p\ge1$.

Apply this construction with $\sigma_j=\eta_j=2^{-j-3}$ and $M_0=j$,
writing $A_j$ for the resulting union and choosing $|A_j|<\epsilon2^{-j}$ and also
$|A_j|<2^{-j}\sigma_i\eta_i/|\mathcal N_i|$ for every $i<j$.
Starting with the empty set, adjoin $A_j$ on odd steps and remove it
on even steps. The indicators converge almost everywhere to $\ind_E$
by summability. The $L^1$ error after step $i$ is at most
$\sigma_i\eta_i/|\mathcal N_i|$. By contractivity and the union bound
the error in all averages in $\mathcal N_i$ is at most $\eta_i$
off a set of measure at most $\sigma_i$. At odd steps the current set contains
$A_i$, while at even steps it lies in the complement of $A_i$.
Borel--Cantelli, applied to the exceptional sets of total measure
at most $2\sum_i\sigma_i$, gives
averages at least $1-3\eta_i$ at all sufficiently late odd steps
and at most $3\eta_i$ at all sufficiently late even steps, almost
everywhere. Thus $|E|<\epsilon$, and the upper limit forces $|E|>0$.
\end{proof}

\subsection{The chain criterion}

\begin{proof}[Proof of Theorem~\ref{th:chain}]
Restrict to $k\le K$ and let $A=B_K$. If $A=1$ the maximum
is the identity on nonnegative inputs. Otherwise use the prime powers
in $A$ as the factors $a_i$. The baseline field in coordinate
$i$ at time $k$ is given by the subgroup of order $\gcd(a_i,B_k)$.
At an exceptional coordinate one can use any divisor of this order.
All subgroups in a given prime power are nested, so the local norm
is at most $p'$ by Doob's inequality. For $r\ge1$, Theorem~\ref{th:product}
and the observation following its proof give the desired inequalities.
For $r=0$ the baseline maximum alone has norm at most $p'$ by Doob's inequality.
Integrate in $u$ and use monotone convergence in $K$.
Condition \eqref{eq:var} reduces the variable case to a fixed allowance.

If \eqref{eq:var} fails, take $k$ with $\min(r_k,\om(B_k))\ge2h$.
Among the full prime powers in $A=B_k$ choose $h$ based on primes at least
$h$. For each $i$ retain the $i$th chosen power alone among the chosen ones
and keep all unchosen powers. The resulting denominators satisfy
Lemma~\ref{lem:private}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:var} assuming Theorem~\ref{th:main}]
If $r_*=\infty$, \eqref{eq:var} fails and Theorem~\ref{th:chain} applies.
Otherwise the effective allowances $\min\{r_k,\om(B_k)\}$ are eventually at most
$r_*$. The omitted initial stages add a finite maximum of positive contractions
on $L^1$ and on $L^p$. Thus the upper bounds persist, since $\Phi_B(t)\ge t$.
For the lower bounds take the infinite subsequence on which the effective
allowance equals $r_*$. Divisibility makes every $e_{k,j}$ nondecreasing, so this
subsequence has the same $d,\hc$ as the original chain. All denominators with
at most $r_*$ changes on that subsequence are available. This gives both the
norm lower bound and \eqref{fail}.
\end{proof}

Whenever the maximal operator is bounded on $L^p$, $1<p<\infty$, we have
$R_nf\to\int_\T f$ almost everywhere along the family as $n\to\infty$.
Indeed the identity holds eventually on trigonometric polynomials by the
multiplier formula. Approximate $f$ in $L^p$ by such polynomials and apply
Chebyshev's inequality and the maximal bound to their difference from $f$.
This convergence assertion is understood only for unbounded families.

\begin{corollary}\label{cor:lcm}
Let $D$ consist of the least common multiples obtained from $d$
fixed chains. For $1<p<\infty$ the maximal operator for
$\{n:n\mid B,\ \om(B/n)\le r\text{ for some }B\in D\}$ has norm at most $C_{p,r}^d$.
\end{corollary}
\begin{proof}
For $B=\operatorname{lcm}(B^{(1)},\ldots,B^{(d)})$ let
$n_j=\gcd(n,B^{(j)})$. Then $n=\operatorname{lcm}(n_1,\ldots,n_d)$
and each $B^{(j)}/n_j$ divides $B/n$. Thus
$R_n=\prod_{j=1}^d R_{n_j}$ by the multiplier formula. Positivity
bounds the maximum by a composition of $d$ maximal operators
from Theorem~\ref{th:chain}.
\end{proof}

\subsection{Groups of primes}
Partition the primes into disjoint groups. Write $b_i(k)$ for the
part of $B_k$ supported on group $i$. Specify, for each $i,k$, an
arbitrary collection of divisors of $b_i(k)$ including $b_i(k)$.
Allow simultaneous replacement of at most $r\ge1$ of the $b_i(k)$
by any of their specified divisors. For a given group $i$ let
$K_i$ be the norm on the circle of the maximal operator over its
specified divisors at \emph{all} times.
\begin{corollary}\label{cor:groups}
The norm of the resulting maximum on $L^p$, $1<p<\infty$, lies between
$\sup_i K_i$ and $C_{p,r}\sup_{|S|\le r}\prod_{i\in S}K_i$.
\end{corollary}
\begin{proof}
At a finite truncation use the group parts of $B_K$ as factors,
omitting the trivial ones. A one-group norm equals the corresponding
finite circle norm by the same residue decomposition and by testing
on functions of just that coordinate. Apply Theorem~\ref{th:product}
and pass to the limit.
\end{proof}

\subsection{Independent choices in blocks}

Fix a nonempty collection $\cA$ of sets of size at most $r$, and for each $i$
choose a nonempty family $\mathcal B_i$ of divisors of $b_i$.
Let $M$ correspond to all $n(k,T,d)$ with $T\in\cA$, $T\subseteq[k]$,
$d_i\in\mathcal B_i$ for $i\in T$. Let $K_i^*$ be the $L^p$ norm of the
one-coordinate maximum over $\mathcal B_i$ on $\Z/b_i\Z$.

\begin{corollary}\label{cor:fixed}
For $1<p<\infty$,
\begin{equation}\label{eq:fixed}
 \sup_{T\in\cA}\prod_{i\in T}K_i^*
 \le \|M\|_{p\to p}
 \le C_{p,r}\sup_{T\in\cA}\prod_{i\in T}K_i^*.
\end{equation}
The same comparison holds on finite probability products, with the exceptional
averages replaced by finite families of positive linear operators preserving constants,
and with the supremum taken over sets contained in the product index set.
\end{corollary}
\begin{proof}
For the lower bound, fix $T$ and a prefix containing $T$. A product of
nonnegative one-coordinate extremizers gives the product of the norms because
the choices are independent. For the upper bound, on a finite prefix use the
identity in coordinate $i$ until $i$ enters the prefix, and total expectation
thereafter. Add the prescribed operators as choices once $i$ has entered.
They preserve constants, so \eqref{eq:refine} holds, and
$$
 K_i\le ((K_i^*)^p+2)^{1/p}\le 3^{1/p}K_i^* .
$$
Apply the normalized conclusion of Theorem~\ref{th:product}, removing the
normalizations only for the sets $T\in\cA$. Monotone convergence gives
\eqref{eq:fixed}. In the lower bound $K_i^*$ includes the identity only if
it is prescribed once the block has entered.
\end{proof}

If all divisors are allowed and $\sup_i\om(b_i)=\infty$, choose a block with
at least $2h$ prime factors and select $h$ of its full prime powers with bases
at least $h$. At the prefix ending with that block, replace it in turn by each
of the selected powers. Lemma~\ref{lem:private} proves the negative assertion
of Theorem~\ref{th:blocks}.

\begin{proposition}\label{prop:variable}
At prefix $k$ allow all omissions of exactly $r_k$ indices, where
$r_k$ is an integer with $0\le r_k\le k$. The maximum is bounded on some, equivalently every,
$L^p$, $1<p<\infty$, if and only if the $r_k$ with $r_k<k$ are bounded.
For omissions of at most $r_k$ indices the condition is boundedness of
the whole sequence. In either unbounded case there is a set of
arbitrarily small positive measure whose averages have upper limit
one and lower limit zero almost everywhere along the denominators
tending to infinity.
\end{proposition}

\begin{proof}
For a bounded allowance, dominate by the family with a common fixed
allowance at least one. Its boundedness follows from Corollary~\ref{cor:fixed} with the sole divisor
$1$ at each exceptional coordinate. Omitting an entire prefix gives only the
denominator one. For the second unbounded case we may take exactly
$\min(r_k,k-1)$ omissions. Hence assume $r_k<k$ is arbitrarily large.
Fix $h$, choose $r_k\ge2h$ and select $h$ factors at least $h$ among the
first $k$. There are enough since all factors are distinct. From the remaining
factors fix $k-r_k-1$ common ones, and retain these together with one of the
$h$ selected factors in turn. Lemma~\ref{lem:private} applies with
$A=\prod_{i\le k}b_i$.
\end{proof}

\section{Moments of conditional averages}\label{sec:one}
\subsection{One exceptional coordinate}
We now use increasing filtrations. The refinements must be conditional expectations,
but those attached to one coordinate need not be nested. The objective is to
distinguish coordinates with uniformly few choices from those with long chains
of choices. The estimate will depend on their local norms at several exponents.

Work on a finite product of finite probability spaces $X_i$
with all points of positive probability. On each coordinate
let $\cF_i(t)$ be an increasing filtration indexed by the
integers $0\le t\le T$, starting with the trivial field and
ending with the full field. Write $\cF_t=\bigvee_i\cF_i(t)$
and let $E_{i,t}$ denote conditional expectation in coordinate
$i$ alone onto $\cF_i(t)$, leaving all other coordinates fixed.

For each $t,i$ take a nonempty finite family $Q_{tij}$ of
conditional expectations in coordinate $i$ onto fields containing
$\cF_i(t)$. The index $j$ enumerates the choices. All fields are
fixed in advance. For integers $v\ge1$ define
$$
 L_i f=\max_{t,j}Q_{tij}|f|,\quad
 K(v)=\max_i\|L_i\|_{L^{v'}(X_i)\to L^{v'}(X_i)},\quad
 v'=v/(v-1),
$$
with $v'=\infty$ for $v=1$, so $K(1)=1$.
For real $q\ge2$ and $N=\lceil4q\rceil$ set
\begin{equation}\label{eq:cost}
       D_N=\max_{v\in\{1,\ldots,N\}}\frac{K(v)}{v N^{1/v}},
       \quad b_K(q)=N D_N .
\end{equation}
In particular $b_K(q)\ge1$.

Let $g_{tij}\ge0$ be measurable with respect to $\cF_t$ and
the full information in $X_i$ together. Define
$$
 Z=\sum_{t,i,j}Q_{tij} g_{tij},\quad
 G_i=\sum_{t,j} g_{tij},\quad
 A=\sum_{t,i,j} E_{i,t} g_{tij}.
$$

\begin{theorem}\label{th:one}
For $q\ge2$,
\begin{equation}\label{eq:singlepot}
 \E Z^q\le [C b_K(q)]^q
            \left(\E A^q+\sum_i\E G_i^q\right)
\end{equation}
with an absolute constant $C$.
\end{theorem}

If $K(v)\le C_0v^\alpha$ with $\alpha\ge0$, then
\begin{equation}\label{eq:rates}
 b_K(q)\lesssim_\alpha C_0
 \begin{cases}
 q/(\log(e+q))^{1-\alpha}, &0\le\alpha<1,\\
 q^\alpha,&\alpha\ge1.
 \end{cases}
\end{equation}
In the first range set $x=(\log N)/v$ and bound
$x^{1-\alpha}e^{-x}$. The second range follows from $v\le N$.
We will use $\alpha=1$ for a full chain of refinements and
$\alpha=0$ for a bounded number of choices.

\subsection{An estimate on each atom}
Fix $q,N$ and set $a=(4eND_N)^{-1}$. For an atom $P$ of
$\cF_i(t)$ write $\E_P$ for normalized integration over $P$.
Every $Q_{sij}$ with $s\ge t$ preserves $P$.
For any functions $u_{sj}\ge0$ on $P$ with $\sum_{s\ge t,j}u_{sj}\le1$
define $U=\sum_{s\ge t,j}Q_{sij}u_{sj}$.
For every integer $1\le v\le N$, duality gives
$$
 \E_P U^v\le K(v)^v \E_P\left(\sum u_{sj}\right)^v
              \le K(v)^v \E_P\sum u_{sj}.
$$
Indeed we test against a nonnegative function on $P$, transfer
each conditional expectation to that function, and dominate by
$L_i$ on its extension by zero. Restricting the output to $P$ and normalizing
both norms by the same factor leaves the bound unchanged. At $v=1$ use equality
of the means.
It follows that
\begin{equation}\label{eq:atom}
       \E_P(1+aU)^N\le 1+N\E_P\sum u_{sj},
\end{equation}
since
$\sum_{v=1}^N\binom Nv a^v K(v)^v\le
 \sum_{v=1}^N(eNaK(v)/v)^v\le N\sum_{v=1}^N4^{-v}$.

\subsection{Products of conditional potentials}
First suppose $A\le1$ and $G_i\le1$ for all $i$. Before processing
the functions at time $t$, condition on the current history
$\cF_t$. In coordinate $i$ let $P$ be the current atom and set
$$
        Y_i=\sum_{s<t,j}Q_{sij}g_{sij},\quad
        W_i=\sum_{s<t,j}g_{sij}.
$$

On the current product atom these sums are functions of the point in $P$ alone.
Indeed, for $s<t$ the information they use in every other coordinate belongs to
$\cF_s\subseteq\cF_t$. This also holds for $Q_{sij}g_{sij}$ because $Q_{sij}$ acts
only in coordinate $i$.
Define
\begin{equation}\label{eq:potential}
 V_i(t)=
 \max_{\substack{u_{sj}\ge0,\ s\ge t\\ \sum_{s,j}u_{sj}\le1-W_i}}
 \E_P\left[
  \left(1+a\left(Y_i+\sum_{s,j}Q_{sij}u_{sj}\right)\right)^N
   -N\sum_{s,j}u_{sj}\right].
\end{equation}
The variables in the maximum are arbitrary functions on $P$.
Compactness gives a maximum and all histories form a finite set.
The zero choice shows $V_i(t)\ge1$, and \eqref{eq:atom} gives
$V_i(0)=1$.

Let $V_i^+(t)$ be the same quantity after adding the terms at time
$t$ to $Y_i,W_i$, with the same range $s\ge t$ in the maximum.
Write $a_{ti}=\sum_j E_{i,t}g_{tij}$.
Adding the current functions $g_{tij}$ to any allocation admissible
after this update gives an allocation admissible before it. Hence
$$
                V_i^+(t)\le V_i(t)+N a_{ti}.
$$
For $t<T$, we also have
$$
          \E[V_i(t+1)\mid\cF_t]\le V_i^+(t).
$$
In fact, the maximizing allocations on the children of $P$ can
be joined into one allocation on $P$ by taking zero at $s=t$.
For $s\ge t+1$ each $Q_{sij}$ preserves every child. Given $\cF_t$,
the value of $V_i(t+1)$ depends only on the child in coordinate $i$.
The accumulated functions through $t$ use no later history in
the other coordinates, and the remaining family in \eqref{eq:potential}
is deterministic. Thus the $V_i(t+1)$ are conditionally independent.

Since $V_i(t)\ge1$, the update estimate gives
$V_i^+(t)\le V_i(t)e^{N a_{ti}}$. Conditional independence now yields
$$
 \E\left[\prod_i V_i(t+1)\mid\cF_t\right]
 \le\prod_i V_i^+(t)\le e^{N\sum_i a_{ti}}\prod_i V_i(t).
$$
Thus $\exp(-N\sum_{s<t,i}a_{si})\prod_i V_i(t)$ is a supermartingale.
The estimate for $V_i^+(t)$ also covers the last update at $t=T$.
After the final update all coordinates are known. Using the zero
allocation and $\prod_i(1+aY_i)\ge1+a\sum_iY_i$ for the updated
values gives $\E[e^{-N A}(1+aZ)^N]\le1$. As $A\le1$,
$$
 e^{-N}\E[(1+aZ)^N-1]\le \E[e^{-N A}((1+aZ)^N-1)]
 \le 1-\E e^{-N A}\le N\E A.
$$
Thus
\begin{equation}\label{eq:bounded}
 \E[(1+aZ)^N-1]\le N e^N \E A .
\end{equation}
The factor $\E A$ will be needed for the selection argument.

\subsection{Dyadic decomposition of the inputs}
Order all triples $(t,i,j)$ by increasing time and break ties
arbitrarily. At a particular term $g=g_{tij}$ let $W_-$ be the
sum of earlier inputs with the same $i$, and $A_-$ the sum of
all earlier terms in $A$. Then $W_-$ uses the current history
and coordinate $i$, whereas $A_-$ and $a_0=E_{i,t}g$ are
$\cF_t$-measurable. For $l\in\Z$ define
$$
 g^{(l)}=\int_0^1 g\,\ind_{\{2^{l-1}<
          \max(W_-+u g,A_-+u a_0)\le2^l\}}\,du .
$$
These terms sum to $g$ and have the required measurability.
Use subscripts $l$ on $A,Z$ and write $G_{i,l}$ for the
corresponding sums. For fixed $i$ the successive intervals
$[W_-,W_-+g]$ have disjoint interiors. Their portions below $2^l$ have
total length at most $2^l$, so $G_{i,l}\le2^l$. The second constraint gives
$$
 E_{i,t}g^{(l)}\le\int_0^1 a_0\,\ind_{\{A_-+ua_0\le2^l\}}\,du,
$$
so $A_l\le2^l$ by the same interval argument for $[A_-,A_-+a_0]$ over all triples.
Write $m_l=\E A_l=\E Z_l$. We have
\begin{equation}\label{eq:mass}
 \sum_l2^{l(q-1)}m_l
 \le \frac{2^{q-1}}q
       \left(\sum_i\E G_i^q+\E A^q\right).
\end{equation}
Indeed $2^l$ is at most twice the maximum on the indicated set.
Bound the power $q-1$ of the maximum by the sum of the two powers.
After summing over $l$ we use
$$
\begin{aligned}
 \int_0^1 g(W_-+ug)^{q-1}\,du
   &=((W_-+g)^q-W_-^q)/q,\\
 \E\int_0^1 g(A_-+ua_0)^{q-1}\,du
   &=\E[(A_-+a_0)^q-A_-^q]/q .
\end{aligned}
$$
The second identity follows by conditioning on $\cF_t$ first. The increments
telescope for each coordinate in the first identity and over all triples in the second.

Set $L=e^2/a$. Applying \eqref{eq:bounded} to each layer divided by
$2^l$ gives for $k\ge l$
$$
 \law\{ Z_l>L2^k2^{-(k-l)/2}\}
   \le 2N e^{-N} m_l 2^{-l}2^{-N(k-l)/2}.
$$
Indeed the threshold for $aZ_l/2^l$ is $e^2 2^{(k-l)/2}$.
For the remaining layers use their first moments. Since
$\sum_{j\ge0}2^{-j/2}<4$,
$$
 \law\{Z>5L2^k\}\le
 \frac1{L2^k}\sum_{l>k}m_l+
  2N e^{-N}\sum_{l\le k} m_l 2^{-l}2^{-N(k-l)/2}.
$$

Multiply by $2^{kq}$ and sum in $k$. For each $l$ the ratios are $2^{1-q}$ for
$k<l$ in decreasing order and $2^{q-N/2}$ for $k\ge l$ in increasing order.
Both sums converge uniformly since $q\ge2$, $N/2-q\ge q$ and $L\ge1$. The result is
bounded by a constant times the left side of \eqref{eq:mass}.
Dyadic integration, with factor $(10L)^q$, proves
Theorem~\ref{th:one}. The series interchanged here have nonnegative terms.

\subsection{Several exceptional coordinates}
Let $P_{t,S}$ denote conditional expectation given $\cF_t$ and
the full coordinates in $S$. For finitely many labels $B$ specify
times $t_B$, sets $T_B$ of at most $r$ indices and choices
$Q_{B,i}=Q_{t_B i j(B,i)}$ for $i\in T_B$.
Let $g_B\ge0$ satisfy $P_{t_B,T_B}g_B=g_B$.
Define
\begin{equation}\label{eq:multi}
 F=\sum_B\left(\prod_{i\in T_B}Q_{B,i}\right)g_B,\quad
 C_S=\sum_{B:T_B\supseteq S}P_{t_B,S}g_B .
\end{equation}
Suppose each $T_B$ meets each of $a$ disjoint classes in exactly
one index, and contains no others. Let $K^{(j)}(v)$ denote the bound
$K(v)$ restricted to class $j$.
\begin{lemma}\label{lem:classes}
With the notation of \eqref{eq:cost}, for every $q\ge2$,
$$
         \E F^q\le
         \left(\prod_{j=1}^a C b_{K^{(j)}}(q)\right)^q
                         \sum_S\E C_S^q .
$$
\end{lemma}
\begin{proof}
For zero classes $F=C_\varnothing$. For the induction step fix
the full values outside the first class. For each $B$, let $i$
be its index in the first class and apply all the other prescribed
$Q_{B,l}$ to $g_B$. The result $v_B$ is a function of the current
history in the first class and its full coordinate $i$. Apply
Theorem~\ref{th:one}, grouping terms with the same labels there.
Integrate in all the frozen coordinates. We describe the two
parts of the right hand side of \eqref{eq:singlepot}.

For $A$ the effect is to replace each $g_B$ by $E_{i,t_B}g_B$
and retain the choices in the remaining classes, since conditional
expectations on distinct coordinates commute. Now fix the first
class instead and use the induction hypothesis on the other classes.
The marginal sums are exactly the original $C_S$ with $S$ avoiding
the first class. Indeed, the other coordinates of the first class
were already used only through their current history.

For $G_i$ keep just the terms with the specified index $i$, without
altering $g_B$, and fix the full first class. Induction now gives
the marginal sums $C_{S\cup\{i\}}$ with $S$ avoiding the first class.
Summing in $i$ and integrating in the first class uses each nonzero
marginal at most once. Any unused coordinates may be frozen
throughout, since each $g_B$ uses them only through its own history.
This proves the lemma.
\end{proof}

Suppose there are at most $h$ designated coordinates with
$K_i(v)=\|L_i\|_{v'\to v'}\le v$, and all remaining coordinates
satisfy $K_i(v)\le D$ for a fixed $D$, for all integral $v\ge1$.
Here $h$ is a nonnegative integer or $\infty$, and $r$ is a nonnegative integer.
Define
$$
     B_0(q)=q^\ell\ba_1(q)^{r-\ell},\quad \ell=\min(h,r).
$$
Then
\begin{equation}\label{eq:multiest}
        \E F^q\le [C B_0(q)]^q\sum_{|S|\le r}\E C_S^q .
\end{equation}
To see this, group the labels by $a=|T_B|$ and the number $u$
of designated indices in $T_B$. Randomly colour the designated
coordinates using $u$ colours and the others using $a-u$ further
colours, independently and uniformly. Leave coordinates uncoloured
if their palette is empty. Keep only labels meeting all $a$ colours.
Each label in the group survives with probability
$(u!/u^u)((a-u)!/(a-u)^{a-u})$, with $0^0=1$. This is bounded
below in terms of $r$. If $F_{a,u}$ is the sum for that group and $F'$ the
sum of its surviving terms, then $\E_{\rm colour}F'=\rho F_{a,u}$ with $\rho$
the displayed probability. Jensen's inequality bounds $\E F_{a,u}^q$ by
$\rho^{-q}\E_{\rm colour}\E (F')^q$. Apply Lemma~\ref{lem:classes} to $F'$. The marginal sums only decrease under
deletion, and \eqref{eq:rates} gives the cost
$C^a q^u\ba_1(q)^{a-u}\lesssim_{r,D} B_0(q)$.
Summing over the finitely many types proves \eqref{eq:multiest}.
Here $u\le\ell$, $a\le r$ and $1\le\ba_1(q)\le q$ for $q\ge2$.
If every coordinate satisfies $K_i(v)\le v$, we may designate all of them,
take $h=\infty$ and obtain $B_0(q)=q^r$ with constants depending only on $r$.

\subsection{Selecting superlevel atoms}
Consider the maximum $\mathcal M f$ of all averages of $|f|$
obtained at a common time $t$ by using a specified refinement
in each of at most $r$ coordinates and the ordinary history
elsewhere. Each such average is the conditional expectation onto a product
partition. The argument works also for a prescribed subfamily of the averages.
For every choice, list the atoms $B$ where the corresponding
average exceeds $\lambda$. Keep their labels even if some
atoms coincide. Process the atoms in increasing order of $t_B$,
breaking ties arbitrarily. Define the current $C_S$ as in
\eqref{eq:multi}, summing only over previously selected atoms.

Each $B$ specifies an atom of $\cF_{t_B}$ together with refined
atoms in coordinates $T_B$. Inside that history atom every old
$C_S$ depends only on the full values in $S$, because the
histories are increasing. Take
$$
       G_B=B\cap\bigcap_{S\subseteq T_B}\{C_S<1\}.
$$
Select $B$ if $\law(G_B)\ge\law(B)/2$ and give it the function
$g_B=\ind_{G_B}$. Otherwise skip it. The new function uses exactly
the allowed information. For $S\subseteq T_B$ the old $C_S$ is measurable for
$P_{t_B,S}$, so its increment $P_{t_B,S}g_B$ is at most one and vanishes
where the old sum is at least one.
Thus, writing $m=\sum_{B\ {\rm selected}}\law(B)$,
\begin{equation}\label{eq:packing}
     C_S\le2,\quad \sum_S\E C_S\le 2^r m,\quad
     m\le 2\E C_\varnothing\le4 .
\end{equation}

Indeed each selected set contributes $\law(G_B)$ to the expectation
of at most $2^r$ sums, including $C_\varnothing$. If $B$ was skipped, the union
of the corresponding bad sets covers more than half of $B$.
For some $S\subseteq T_B$ the old $C_S$
was at least one on a fraction at least $2^{-r-1}$ of the
refined box projected to $S$. Within the history atom this
held for every choice of the remaining coordinates. The final
$C_S$ dominates the old one, so $B$ is contained in
$$
 \left\{\left(\prod_{i\in S}L_i\right)
         \ind_{\{C_S\ge1\}}\ge2^{-r-1}\right\},
$$
where the maxima are composed in any fixed order. At each point of $B$ the
composition dominates the product of the specific averages over the refined
atoms in $S$. If $S=\varnothing$, the composition is the identity.
The $L^2$ norm of this composition is at most
$\max(2,D)^r$. Chebyshev's inequality and \eqref{eq:packing}
give a bound $C\E C_S$ for each such set. Summing over $S$ and adding
the selected atoms gives $\law(\mathcal M f>\lambda)\le C m$.
When only $K_i(v)\le v$ is used, the same proof takes $D=2$ here.

The term of $F$ in \eqref{eq:multi} corresponding to a selected $B$
equals $\ind_B\law(G_B)/\law(B)$. Indeed $g_B$ is constant in the unrefined
coordinates within the current history atom, and the $Q_{B,i}$ average its section
over the entire refined box. Thus this term dominates $\ind_B/2$. Summing the
original superlevel inequalities over the full atoms, and using
$\sum_S\E C_S^q\le 2^{q-1+r}m$ in \eqref{eq:multiest}, gives
\begin{equation}\label{eq:absorb}
       \lambda m\le 2\E[|f| F],\quad
       \E F^q\le m[C B_0(q)]^q\quad(q\ge2).
\end{equation}

\subsection{The endpoint estimate}
For $z\ge1$ take $q=\lceil z\rceil+1$ in \eqref{eq:absorb}.
For every $\epsilon>0$ there exists $A_0$ such that
$$
       \E[F\ind_{\{F>A_0B_0(z)\}}]\le\epsilon m e^{-3z}.
$$
Indeed the left side is at most $m C_1 B_0(z)(C_1/A_0)^{q-1}$
by \eqref{eq:absorb} and $B_0(q)\le C_2 B_0(z)$. Since $q-1\ge z$
and $B_0$ has polynomial growth, choosing $A_0$ sufficiently large suffices. Set $U=|f|/\lambda$.
Use this inequality with $z=1$ on $U\le e$ and with $z=j$ on
$e^j<U\le e^{j+1}$ for $j\ge1$. The part of $\E UF$ above
the respective cutoffs on $F$ is at most $m/4$ for small enough
$\epsilon$. The rest is at most $A_0\E[U B_0(\log(e+U))]$.
Absorbing in \eqref{eq:absorb} gives
\begin{equation}\label{eq:maximal}
       \law(\mathcal M f>\lambda)
            \le C\E[U B_0(\log(e+U))].
\end{equation}

The moment argument allows arbitrary local norms as in
\eqref{eq:cost}. For the absorption step above one can use any
positive nondecreasing doubling majorant of the product of the
costs for all the types under consideration, with the number of classes fixed
and a uniform bound on $\max_i K_i(2)$ for the covering argument.
For example if $K_i(v)\le C_0v^\alpha$ for every coordinate,
\eqref{eq:rates} and the same argument give \eqref{eq:maximal}
with
$$
 B_0(q)=
 \begin{cases}
 [q/(\log(e+q))^{1-\alpha}]^r,&0\le\alpha<1,\\
 q^{r\alpha},&\alpha\ge1 .
 \end{cases}
$$
This is an upper bound. The sharpness argument below uses
the arithmetic structure of the coordinate filtrations.

\section{Sharp estimates on a chain}\label{sec:chain}
\subsection{Prime digits and the upper bound}

We prove Theorem~\ref{th:main}. Write $h=\hc$ throughout this section.
Truncate at $B_K>1$. In the representation of Section~\ref{sec:arithmetic} with
$A=B_K$, let $p_i$ run over the prime divisors of $B_K$ and write
$d_i(k)=v_{p_i}(B_k)$, with $v_p(n)$ the exponent of $p$ in $n$. These indices
refer to fixed primes, in contrast to the rearrangement $e_{k,j}$.
Each residue $X_i=z\bmod p_i^{d_i(K)}$ has independent uniform digits in base $p_i$.
The cosets of the subgroup of order $p_i^{v_{p_i}(n)}$ are the residue classes
modulo $p_i^{d_i(K)-v_{p_i}(n)}$. Thus $R_n$ fixes exactly the first
$d_i(K)-v_{p_i}(n)$ digits in that coordinate, reading from the least significant
digit upwards.

At fixed $u$, read the list of baseline averages $R_{B_k}$ in
decreasing order of $k$. They now give increasing filtrations.
Extend them by all intermediate digit observations and complete
the filtrations at both ends. At added times take just the baseline partition.
At each original time we may reveal
any further digits in the indicated order in at most $r$ coordinates.
This gives exactly the refinements required by $\Dr$.
Every local maximum has $K_i(v)\le v$ by Doob's inequality. If
$h<r$, all but $h$ coordinates admit the additional bound
$K_i(v)\le 1+\sup_k e_{k,h+1}$ by counting the distinct partitions.
If $d=\infty$ or $h\ge r+1$, \eqref{eq:maximal} now gives \eqref{eq:weak} by integration
in $u$ and monotone convergence. For $d<\infty$ and $h\le r$ the profile
in \eqref{eq:profile} is smaller.

In this case only finitely many choices of exponents occur outside the
$h$ unbounded coordinates. For each such choice the maximum is dominated by a
composition of $h$ single-coordinate chain maxima applied to a fixed conditional
average. The initial average can be removed from the resulting integral estimate
by Jensen's inequality for $\Phi_B$.

For completeness, a composition $V$ of $j\ge1$ chain maxima satisfies
$$
 \law(Vf>t)\lesssim_j \int_{|f|>t/2}
 \frac{|f|}{t}(1+\log^+(|f|/t))^{j-1}.
$$
Here $\log^+x=\max(\log x,0)$ for $x>0$. For $j=1$ use Doob's weak $(1,1)$
bound after discarding $|f|\le t/2$. For the induction step let $L$ be the next
chain maximum. By the same weak bound and the $L^\infty$ contraction,
$$
 \law(LVf>\lambda)\le\frac{2}{\lambda}
 \left(\frac{\lambda}{2}\law(Vf>\lambda/2)
 +\int_{\lambda/2}^\infty\law(Vf>t)\,dt\right).
$$
Inserting the induction estimate, the integral for each $|f|>\lambda/4$ involves
$$
 \int_{\lambda/2}^{2|f|}
 (1+\log^+(|f|/t))^{j-1}\,\frac{dt}{t}
 \lesssim_j (1+\log^+(|f|/\lambda))^j .
$$
To obtain the cutoff $|f|>\lambda/2$, apply this bound at level $\lambda/2$ to
$f\ind_{\{|f|>\lambda/2\}}$, using subadditivity and the contraction once more.
At $j=h$ this proves \eqref{eq:weak} with $B(q)=q^{h-1}$ after summation over
the finitely many fixed choices. The extra constant in this case may depend on
the chain.

\subsection{Norm growth and convergence}\label{sec:conv}
The following consequences of \eqref{eq:weak} apply to every family and every
function $B$ in Section~\ref{sec:intro}.
Using the $L^\infty$ contraction, apply \eqref{eq:weak} at level
$\lambda/2$ to $f\ind_{\{|f|>\lambda/2\}}$. Integrating in
$\lambda$ gives for $1<p\le2$
$$
 \|M_{\cD} f\|_p^p
 \lesssim\|f\|_p^p\int_1^\infty t^{-p}B(\log(e+t))\,dt
 \lesssim\|f\|_p^p p'B(p').
$$
Indeed, Tonelli's theorem and $t=2|f|/\lambda$ give the first integral.
With $y=\log t$ the integrand becomes $e^{-(p-1)y}B(\log(e+e^y))\,dy$.
Up to $p'$ the integral is at most $Cp'B(p')$. On
$[2^j p',2^{j+1}p']$ its bound is $Cp'B(p')2^{C(j+1)}e^{-2^j}$ by
doubling and $(p-1)p'\ge1$. Taking $p$th roots yields \eqref{eq:strong}.

For $f\in L^{\Phi_B}$ and each $\eta>0$, doubling gives
$\int_\T\Phi_B(|f|/\eta)<\infty$. By truncation and then Fej\'er approximation
there are trigonometric polynomials $P$ making both $\|f-P\|_1$ and
$\int_\T\Phi_B(|f-P|/\eta)$ arbitrarily small. For the first approximation
use dominated convergence, and for the bounded truncation use uniform
boundedness of its Fej\'er means and their convergence in measure, splitting
the error by convexity at scale $\eta/2$. Eventually $R_nP=\int_\T P$,
so \eqref{eq:weak} applied to $f-P$ makes the set where
$\limsup_n|R_n f-\int_\T f|>2\eta$ null. Now let $\eta$ decrease to zero.

\subsection{From finite examples to divergence}\label{lower}

Suppose that for every sufficiently large real $t$ there are a set $C_t$
and a finite subfamily $\cD_t\subseteq\cD$ with $\min\cD_t\to\infty$ and
\begin{equation}\label{eq:example}
 |C_t|\lesssim [tB(\log t)]^{-1},\quad
 |\{tM_{\cD_t}\ind_{C_t}\ge c\}|\ge c
\end{equation}
for some constant $c>0$. We first show that \eqref{eq:example} implies
\eqref{fail}, even if the averages realizing the bound use different prefix
endpoints. Let $\liminf\Psi/\Phi_B=0$ at infinity.
For each $j\ge1$ choose $s_j$ large and apply \eqref{eq:example} with $t_j=s_j/(j2^j)$.
We may ensure that the denominators exceed $j$ and
$|C_{t_j}|\Psi(s_j)\le2^{-j}$, since for fixed $j$ we have
$B(\log t_j)/B(\log s_j)\to1$ as $s_j\to\infty$. More precisely,
$|C_{t_j}|\Psi(s_j)$ is at most $Cj2^j\Psi(s_j)/\Phi_B(s_j)$ for all
sufficiently large $s_j$, so the lower limit suffices.
Translate each example independently and uniformly on $\T$.
At every fixed point the events in \eqref{eq:example} are independent,
each with probability at least $c$. By Borel--Cantelli and Fubini
there are fixed translations $y_j$ giving infinitely many successes
at almost every point. For
$$
 f=\sum_{j\ge1}2^{-j}s_j\ind_{C_{t_j}+y_j}
$$
Jensen's inequality gives $\int_\T\Psi(f)\le\sum_j2^{-j}|C_{t_j}|\Psi(s_j)$,
and each success gives an average at least $cj$. For the infinite sum
one first includes a zero term of weight $1-\sum_{j=1}^J2^{-j}$
in the finite Jensen inequality, then applies monotone convergence.
Since $\Psi$ grows at least linearly at infinity, $f$ is integrable.
A change of representative on a null set affects only a null set of points over
all denominators. This proves \eqref{fail}.

\subsection{Choosing digits on the given chain}
Define integers $a,b$ by
$$
 (a,b)=
 \begin{cases}
 (\min(r,h-1),0),& d<\infty,\\
 (\min(r,h),r-\min(r,h)),&d=\infty .
 \end{cases}
$$
Thus $B(q)=q^a\ba_1(q)^b$. We construct \eqref{eq:example} for $\Dr$, keeping
every denominator above any prescribed bound.
Let $T=t$ if $b=0$ and $T=\sqrt t$ otherwise. We use $a+1$
chains of $L=\lceil 4\log T/\log 2\rceil$ independent trials.
When $b>0$ we will also use single trials in a finite group of
additional primes.

Fix $k_*$ with $B_{k_*}$ above the prescribed bound. If
$d<\infty$, choose $a+1$ primes with unbounded exponents.
If $d=\infty$, choose $a$ primes whose exponents grow by at
least $L$ beyond their values at $k_*$ at some common time.
In the infinite case with $a>0$, take $k$ with $e_{k,a}\ge e_{k_*,1}+L$.
Each of the $a$ largest exponents at that time has grown by at least $L$.
In the finite case use the unboundedness of each of the first $a$ chosen
exponents and their monotonicity. Choose $k_0\ge k_*$
so that the first $a$ chosen primes have all had this growth.
If $b>0$, take $k_0$ late enough also to include as many
additional large primes as needed below, none among the first
$a$ or dividing $B_{k_*}$.

Next take $k_0<k_1<\cdots<k_L$. When $d<\infty$ require the
exponent of the last chosen prime to increase at every step.
When $d=\infty$ require at least one new prime at every step.
Work in the residue representation for $B_{k_L}$.
At transition $j$ mark one digit of the last prime in the finite
case, or of a newly introduced prime in the infinite case.
If its index is $i$, choose the digit number, starting at one
for the least significant digit, in
$$
       (d_i(k_L)-d_i(k_j),\ d_i(k_L)-d_i(k_{j-1})].
$$
This digit is fixed by $R_{B_{k_{j-1}}}$ and averaged by
$R_{B_{k_j}}$. The transition intervals in a given coordinate are disjoint.
Read the marks in reverse order. At time $k_j$ precisely the marks of
transitions $L,L-1,\ldots,j+1$ are kept. Thus any initial length $s_{a+1}$
of this last chain is realized by taking $j=L-s_{a+1}$.

For each of the first $a$ primes, use the $L$ successive digits
starting with number $d_i(k_L)-d_i(k_0)+1$. At any of the chosen
times, changing the exponent to $d_i(k_0)-s_i$ keeps exactly
the first $s_i$ tested digits, $0\le s_i\le L$. This gives
$a$ independently adjustable chains, since
$d_i(k_*)\le d_i(k_0)-s_i\le d_i(k_j)$ for every $0\le j\le L$.
All the marked digits for the last chain are in other coordinates.
For each additional prime used when $b>0$, take its \emph{most}
significant digit in the final prime power. Every chosen time
averages this digit because the exponent is already positive
at $k_0$. Changing the exponent to zero keeps the digit.
The least significant digit need not have this property if the
exponent grows later. For instance, modulo $P^2$ the order-$P$ subgroup
fixes the lowest digit and averages the highest.

We will change at most $b$ of the additional primes. They do not occur in $B_{k_*}$,
and $a+b\le r$.
Thus all the choices are admissible, and all the resulting
denominators remain multiples of $B_{k_*}$.

\subsection{The long chains}
Take success at each digit of prime base $P$ to have probability
$\lfloor P/2\rfloor/P\in[1/3,1/2]$. Write $v_{ju}$ for these
probabilities, where $j=1,\ldots,a+1$ and $u=1,\ldots,L$.
Let $C$ be the event that all of these trials succeed, of probability
$\pi$. For initial success counts $s=(s_1,\ldots,s_{a+1})$ define
$$
 H_j(s_j)=\sum_{u=s_j+1}^L-\log v_{ju},\quad
 H(s)=\sum_j H_j(s_j).
$$
On the event of exactly these initial success counts, the choice
just made gives the average $e^{-H(s)}$ of $\ind_C$. The event
has probability between $2^{-a-1}\pi e^{H(s)}$ and
$\pi e^{H(s)}$, since we require at most one failure per chain.
Different count vectors give disjoint events.

For the first $a$ chains choose the remaining lengths $L-s_j$
arbitrarily between one and
$\lfloor\log T/(2(a+1)\log3)\rfloor$.
The first $a$ terms sum to at most $(\log T)/2$. Take the largest
$L-s_{a+1}$ for which $H(s)\le\log T$. Since each step adds at most $\log3$
and $L\log2\ge4\log T$, we obtain $\log T-\log3\le H(s)\le\log T$.
There are at least $c_a(\log T)^a$ such vectors, each with probability at
least $2^{-a-1}\pi T/3$. Thus $T$ times the maximum is at least one
on a region of probability at least $b_0=c\pi T(\log T)^a$.
Take the union of $\lceil1/b_0\rceil$ independent uniform translates
of $C$ in the product of the full prime power coordinates used
for the long chains. The averages commute with these translations,
regardless of carries between digits. The expected size of the union
of translated success regions is at least $1-e^{-1}$. We can fix
translations attaining at least this size, with total input measure
at most $C_1/(T(\log T)^a)$.
This proves \eqref{eq:example} if $b=0$.

\subsection{The additional primes}
For $b>0$, let $l>2b$ be the least integer with $l^{l-b}\ge T$. For large $T$,
$$
 0\le(l-b)\log l-\log T
 \le(l-b)\log l-(l-1-b)\log(l-1)\le\log l+1 .
$$
Hence $l\sim\log T/\log\log T$. For $\sigma=(Tl^b)^{-1/l}$ we have
$0\le\log(l\sigma)\le(1+\log l)/l$ and therefore $1/l\le\sigma\le2/l$.
Use $l$ additional primes greater than $4l^2$ and take success
probabilities $\lfloor P\sigma\rfloor/P$ on their designated digits.

Rounding retains a fraction at least $1-1/(4l)$ of each probability.
Since $(1-1/(4l))^l\ge 3/4$, the intersection has probability between $1/(2Tl^b)$ and
$1/(Tl^b)$. At least $b$ successes occur with probability bounded
below, since the probability of exactly $b$ successes is at least
$\binom lb(2l)^{-b}(1-2/l)^{l-b}$. Setting the exponents of $b$
successful primes to zero gives an average of the intersection
indicator at least $(2Tl^b)^{-1}(l/2)^b$.
This works at every chosen time. Intersect the event that all $l$ trials succeed
with the enlarged input for the long chains. At each chosen time the averages factor over the two
groups of primes. The input measure is at most $C/(T^2(\log T)^a l^b)$,
and on a region of measure bounded below the maximum is at least $c/T^2$.
Since $T^2=t$ and $l\sim\ba_1(\log t)$, this proves \eqref{eq:example}.
Taking the prescribed lower bound for the denominators to be $t$, we obtain
\eqref{fail} by Section~\ref{lower}.

\subsection{The norm lower bound}
For $p'$ large take $t=\exp(p')$ and use the long chains before
taking translates. The ratio of $p$th powers of the output and
input norms for $\ind_C$ is at least
$$
 c\sum_{0\le s_1,\ldots,s_{a+1}\le L}
       e^{-(p-1)H(s)}\gtrsim L^{a+1},
$$
since $(p-1)L$ is bounded and $H(s)\le(a+1)L\log3$.
If $b>0$, multiply the input by the intersection indicator from
the preceding subsection. The corresponding choices contribute
an additional factor at least $c l^b T^{1-p}\gtrsim l^b$ to
the ratio, by dividing the output contribution $\gtrsim T^{-p}$ by the input
measure at most $1/(Tl^b)$. Since $L\sim p'$ and, for $b>0$,
$l\sim\ba_1(p')$, we have a lower bound of order $p'B(p')$ for the ratio
of $p$th powers. This gives the reverse of \eqref{eq:strong},
since $[p' B(p')]^{1/p'}$ is bounded. For bounded $p'$ test
on constants.
All constants in the construction are uniform in the chain for fixed $r$.
This finishes the proof of Theorem~\ref{th:main}.

\section{Selection and decoupling}\label{sec:select}
\subsection{Conditional averages on cylinders}

We work with a finite prefix $k\le N$. The arguments apply both to all divisor
substitutions in Theorem~\ref{th:blocks} with $D<\infty$, where we set
$h=\hb$, and to any family of whole omissions with $|T|\le r$.
In the second case set $h=0$, independently
of the factorizations of the $b_i$. On the product of the residue spaces
$X_i=\Z/b_i\Z$, use $X_i$ also for the random coordinate.
The average in \eqref{eq:blocks} keeps the tail $X_{>k}$ fixed.
It averages the first $k$ coordinates, except that in each
$i\in T$ the average is restricted to a coset of the subgroup
of order $d_i$. Let $L_i$ now denote the maximum for the coset
partitions of this single block.
For whole omissions these are singleton partitions, so $L_i$ is the identity
on nonnegative functions. In either setting, for integral $v\ge2$,
\begin{equation}\label{eq:one}
       \|L_i\|_{v/(v-1)\to v/(v-1)}\le C v^h .
\end{equation}
For arbitrary substitutions, split the block into its prime powers. At most $h$ of
these require Doob's inequality with constant $v$.
Each remaining chain has length at most $1+\sup_i f_{i,h+1}$.
Use the sum bound there and compose the positive maxima.
For $v=1$ we have the $L^\infty$ contraction.

Already \eqref{eq:maximal} with $\alpha=h$ gives the unrestricted upper bounds.
Indeed, read the prefix endpoints in reverse order, taking the tail as the history
and the prescribed coset partitions as refinements. Including the identity before a
coordinate enters the prefix and its total average afterwards adds at most two to
the local norm, which preserves the growth in \eqref{eq:one}.
For trees and graphs, two families in which $|T|$ is the same can have different
endpoints. We therefore track the actual indices in each moment. We give the argument
also for cosets, which shows how their local norms affect the count.

Fix the auxiliary variable $u$ of Section~\ref{sec:arithmetic}.
Write $M$ for the truncated product maximum. For each choice
of $k,T,(d_i)$, take all atoms $A$ on which the average of $|f|$
exceeds $\lambda$. Each atom specifies tail values through an
event $J_A$ on $X_{>k_A}$ and a box
$$
       Q_A=\prod_{i\in T_A}Q_{A,i}
$$
of cosets. Retain the labels even if some atoms coincide. Process
them in decreasing order of $k_A$, breaking ties arbitrarily.
For each selected atom we will choose $G_A\subseteq Q_A$ of at
least half its measure. For the current selection $\cS$ set
\begin{equation}\label{eq:C}
 C_S(X)=\sum_{\substack{A\in\cS\\S\subseteq T_A}}
    \ind_{J_A}(X_{>k_A})
    \int \ind_{G_A}(X_S,z_{T_A\setminus S})\,d\law_{T_A\setminus S}(z)
\end{equation}
for $S\subseteq[N]$, where $\law_I$ is the product law on $I$.

When processing $A$, the old $C_S$ for $S\subseteq T_A$ depends only on $X_S$
once the tail of $A$ is fixed, since every previous endpoint is at least $k_A$. Take $G_A$ to consist
of the points of $Q_A$ where all these $C_S$ are less than one.
Select $A$ if $|G_A|\ge |Q_A|/2$ and otherwise skip it. Here sizes
are measured in the indicated product law. Every new summand in
\eqref{eq:C} is at most one and is supported where the old $C_S$
was less than one. Hence at the end
\begin{equation}\label{eq:load}
 C_S\le2,\quad
 \sum_S\E C_S\le 2^r m,\quad
 m=\sum_{A\in\cS}\law(A)\le4 ,
\end{equation}
since $\E C_\varnothing\ge m/2$ and each selected atom contributes to
$2^{|T_A|}$ of the sums, with expectation at most $\law(A)$ in each.

If $A$ is skipped, the union of the bad sets covers over half of $Q_A$.
There are at most $2^r$ such sets, each depending on its own projection.
Hence some $S\subseteq T_A$ had $C_S\ge1$ on
at least a fraction $2^{-r-1}$ of the projected box in $X_S$.
The old inequality held for every value of the other coordinates
with the specified tail. It persists for the final $C_S$ by
monotonicity. Consequently the skipped atom lies in
$$
 \left\{\left(\prod_{i\in S} L_i\right)
       \ind_{\{C_S\ge1\}}\ge 2^{-r-1}\right\}
$$
with the positive maxima composed in any fixed order. Indeed one may choose
the partitions having the factors of the projected box as atoms. Their
product averages the indicator over that box at every point of $A$.
By \eqref{eq:one} at $v=2$ the measure of this set is at most
$C\E C_S$. Summing over $S$ and using the original averages
on the selected atoms gives
\begin{equation}\label{eq:cover}
 \law(Mf>\lambda)\le C m,\quad
 \lambda m\le\E[|f|F],\quad F=\sum_{A\in\cS}\ind_A .
\end{equation}
In particular $F$ counts the full boxes. There is no lower bound
assumed for the average of $|f|$ on the retained parts.

\subsection{Successive decoupling}
Fix a class $|T_A|=\ell>0$ and write $T_A=\{i_1<\cdots<i_\ell\}$,
with the dependence of the indices on $A$ understood. Let $H$
be its contribution to $F$. Take independent copies
$X^{(1)},\ldots,X^{(\ell)}$ of the entire array, independent of $X$.
Define
$$
 H^*=\sum_{A\text{ in the class}}\ind_{J_A}(X_{>k_A})
          \prod_{j=1}^\ell\ind_{Q_{A,i_j}}(X^{(j)}_{i_j}).
$$
Then for all $q\ge1$ we have
\begin{equation}\label{eq:dec}
             \|H\|_q\le C^\ell\|H^*\|_q
\end{equation}
with an absolute $C$. This is a successive application of Lemma~\ref{lem:dec}.
The same proof applies after any further subdivision of the class according
to the sets $T_A$.

Replace positions $j=1,\ldots,\ell$ in order. At step $j$ place
all previous copies in the initial sigma field. Combine the terms
with $i_j=i$ into one summand and reveal
$(X_i,X^{(j)}_i)$ in descending order from $i=N$ to $1$.
The old and new summands are the same function of $X_i$ and
$X^{(j)}_i$, respectively, with that function determined by
the past. Indeed the later positions have indices greater than
$i$, and all tail coordinates have indices greater than $k_A\ge i$.
Given $X$ and all previous copies, the new summands are independent
and have the prescribed conditional laws. The lemma applies to each step,
and the constant remains independent of $q$.

At a fixed $X=x$, let $\mathcal H(x)$ denote the atoms of this class satisfying
their tail conditions, and set $m_H(x)=\sum_{A\in\mathcal H(x)}\law_{T_A}(G_A)$.
For all $S$ and all prescribed values $z_S$ we have
\begin{equation}\label{anch}
 \sum_{\substack{A\in\mathcal H(x)\\ S\subseteq T_A}}
 \int \ind_{G_A}(z_S,y_{T_A\setminus S})\,d\law_{T_A\setminus S}(y)\le2.
\end{equation}
In fact, change $x$ on $S$ to the prescribed values. This leaves the relevant
tails unchanged since $S\subseteq[k_A]$, and the sum is bounded by
\eqref{eq:load} at the modified point. For whole omissions every box is
a singleton and selection gives $G_A=Q_A$. In that case we can pass directly
to the counting argument below.

\subsection{Sections of retained sets}
Fix $X=x$ and keep only the atoms whose tail conditions hold.
For each of these define $G_{A,\ell}=G_A$ and work backwards.
For $j=\ell,\ldots,1$ let $G_{A,j-1}$ consist of the points
$z$ in the product of the first $j-1$ factors of $Q_A$ such that
$$
 \law_{i_j}\{v:(z,v)\in G_{A,j}\}
       \ge \delta\,\law_{i_j}(Q_{A,i_j}),\quad \delta=1/(4r).
$$
The relative measure decreases by at most $\delta$ at each step,
since the discarded sections have relative mass less than $\delta$.
Thus the relative measure at step zero is at least $1/2-\ell\delta\ge1/4$,
so $G_{A,0}$ contains the unique empty tuple.

For every $j,i$ take $W_{j,i}$ to be a product of $h$ independent
exponential variables of mean one, with all the variables mutually
independent and independent of the arrays. For $h=0$ take $W_{j,i}=1$.
Thus $\E W_{j,i}^v=(v!)^h$ for every integer $v\ge0$.
Write $Z_a=X^{(a)}_{i_a}$ within each summand and define
$$
 H_j=\sum_{A}
     \ind_{G_{A,j}}(Z_1,\ldots,Z_j)
     \prod_{a=j+1}^{\ell}\ind_{Q_{A,i_a}}(Z_a)
     \prod_{a=1}^j W_{a,i_a}.
$$
Here and below the sum is over the fixed class satisfying the tail
conditions at $x$. Thus $H_0=H^*$ at this $x$. We show that
\begin{equation}\label{eq:replace}
         \E H_{j-1}^q\le C^q \E H_j^q,\quad q\ge1\text{ integral},
\end{equation}
where expectations are over the copies and the auxiliary weights.

Condition on the other positions and the weights from earlier steps.
Group the terms with $i_j=i$. Before the replacement, this group
is $U_i=\sum_A c_A\ind_{Q_{A,i}}$ in variable $X_i^{(j)}$,
with $c_A\ge0$. Retain only terms whose first $j-1$ variables
belong to $G_{A,j-1}$. After replacement the group is at least
$W_{j,i}V_i$, where $V_i=\sum_A c_A\ind_{E_A}$ and $E_A$
is the section of $G_{A,j}$ inside $Q_{A,i}$ of relative measure
at least $\delta$. For $\eta\ge0$,
$$
      \int U_i\eta\le\delta^{-1}\int V_i L_i\eta
$$
because $L_i\eta$ dominates the average over $Q_{A,i}$ throughout
that atom. By duality and \eqref{eq:one}, including the contraction
at $v=1$, we get
$$
 \E U_i^v\le (C v^h)^v \E V_i^v
      \le C_1^v\E (W_{j,i}V_i)^v \quad (v\ge1\text{ integral}),
$$
where $v^v\le e^v v!$ was used in the second step.
The groups at distinct indices $i$ are independent under our
conditioning. The multinomial theorem gives \eqref{eq:replace}
since the multiplicities sum to $q$. Integrating the conditioning
variables is legitimate even when a previous position has used
the same numerical label, as its copy and weights are separate.

\subsection{Counting the repetitions}
In the moment of $H_\ell$, each of the
$\ell$ positions gives a partition $\pi_j$ of $[q]$ according to
equality of indices across the $q$ terms. With these partitions
fixed, integration over the $W$'s contributes the factor
$$
          \prod_{j=1}^\ell\prod_{D'\in\pi_j} (|D'|!)^h .
$$
The remaining contribution of all terms with these partitions
is at most $2^{q-1}m_H(x)$. To prove this, fix the atoms in
the first $q-1$ terms and condition on their copied variables.
In the last term the repeated indices in each position and their
values are prescribed. Let $S$ be the set of these indices, and
discard inconsistent prescriptions. The other variables are fresh and independent. An index previously used
in a different position still gives a fresh variable in the current position. After integration,
the sum over compatible last
atoms is bounded by $C_S$ evaluated at $x$ with the values on $S$
changed to the prescribed ones. Indeed these changes do not affect
the tail of any compatible atom, and its indices must be in
increasing order, so that no extra multiplicity occurs. This
bound is at most two by \eqref{eq:load}. Discard any further
restrictions on the earlier terms and repeat until only the first
term remains, which gives $m_H(x)$.

In particular, for whole omissions let $P_H(q)$ count the possible ordered
lists of $\ell$ partitions for this class. Without weights we have
\begin{equation}\label{patterns}
 \E[(H^*)^q\mid X=x]\le 2^{q-1}m_H(x) P_H(q).
\end{equation}
Here $H_\ell=H^*$ because the sections of a singleton are retained throughout.
This form will allow us to count fewer patterns for trees and graphs.

For one position the sum of the weights over all partitions is
$W_h(q)=\sum_\pi\prod_{D'\in\pi} (|D'|!)^h$.
The exponential generating functions for $h=0,1$ are respectively
$$
          \exp(e^z-1),\quad \exp\!\left(\frac z{1-z}\right),
$$
by forming unordered collections of nonempty blocks.
Evaluation at $z=\tfrac12\log(q+1)$ and $z=1/2$, respectively,
shows that
$$
 W_0(q)^{1/q}\lesssim q/\log(e+q),\quad W_1(q)\le e2^q q! .
$$
For $h\ge1$, $W_h(q)\le (q!)^{h-1}W_1(q)$.
Consequently the cost of the $\ell$ positions, after taking the
$q$th root, is at most $C B(q)$. Since $\int m_H(x)\,d\law(x)$
is at most the selected mass in this class, \eqref{eq:replace}
and \eqref{eq:dec} imply
\begin{equation}\label{eq:moment}
       \E F^q\le m[C B(q)]^q,\quad q\ge1\text{ integral}.
\end{equation}
Here the class $\ell=0$ is bounded by $C_\varnothing\le2$ since every
selected part in it is the entire box. For $J$ classes we used
$(\sum H)^q\le J^{q-1}\sum H^q$, with $J\le r+1$ in the unrestricted case.
This proves \eqref{eq:moment} with the functions $B$ of Theorems~\ref{th:blocks}
and~\ref{all}. For restricted omissions it suffices by \eqref{patterns}
and \eqref{eq:dec} that a bounded number of classes satisfy
$P_H(q)^{1/q}\lesssim B(q)$, or directly that
$\E[(H^*)^q\mid X=x]\le m_H(x)[CB(q)]^q$.

\subsection{Consequences of the moment bound}
For the full counting function $F$ in \eqref{eq:cover}, \eqref{eq:moment}
implies \eqref{eq:absorb} with $B_0=B$ for the integer values $q\ge2$.
The argument giving \eqref{eq:maximal} uses only those values. Integrate the resulting
bound in $u$ and use monotone convergence to obtain \eqref{eq:weak}.
The strong estimates and almost everywhere convergence follow from
Section~\ref{sec:conv}.

\section{Coprime blocks and paths in trees}\label{sec:sharp}
\subsection{Appending independent trials}\label{sec:append}
For divergence we use Section~\ref{lower} throughout.
For whole omissions we shall construct the stronger example
\begin{equation}\label{single}
 \law(C)\sim [t B(\log t)]^{-1},
 \quad
 \law\left(\max_T tR_{n(k,T)}\ind_C\ge c\right)\ge c
\end{equation}
where $C$ depends only on the first $k$ coordinates and the maximum uses a
fixed prefix with admissible sets $T$. We require the denominators used to
tend uniformly to infinity with $t$. This gives \eqref{eq:example}. Since the same
$T$ are admissible at every longer prefix, we can also obtain the norm lower bound.

For the norm take $p'$ large and $t=\exp(p')$. Append
$L=\lfloor p'\rfloor$ new coordinates on which we choose independent
events $A_i$ of probabilities $v_i\in[1/3,1/2]$. Such a probability
is available on every uniform space of size at least two.
Test on $\ind_C\prod_{i=1}^L\ind_{A_i}$. In \eqref{cond} we may first
choose $T$ and then increase the prefix by any $j$ from $0$ to $L$.
The maximum over this subfamily is the product of the old maximum and the
chain maximum for the appended coordinates. By \eqref{single} the old ratio of $p$th powers of norms is at least
$c_1 t^{1-p} B(p')\gtrsim B(p')$ since $t^{1-p}=e^{-p}$.
If the last failure among the new events occurs at $i$, averaging
through $i$ gives $\prod_{j\le i}v_j$. Thus the new chain contributes
a further factor of at least
$$
 \sum_{i=1}^L (1-v_i)\left(\prod_{j\le i}v_j\right)^{p-1}
 \gtrsim p'.
$$
Indeed $(p-1)L\le p\le2$, so each summand is at least $1/18$.
Taking $p$th roots preserves the resulting order since
$[p'B(p')]^{1/p'}$ is bounded. For bounded $p'$ test on constants.

\subsection{Arbitrary omissions}
Let $l>2r$ be least with $l^{l-r}\ge t$. The two consecutive thresholds give
$$
 \log t=(l-r)\log l+O(\log l),\quad l\sim\ba_1(\log t),\quad
 \frac1l\le\sigma=(tl^r)^{-1/l}\le\frac2l
$$
for all sufficiently large $t$. Choose $l$ coordinates with $b_i\ge4l^2$ and
independent events of probabilities $p_i=\lfloor b_i\sigma\rfloor/b_i$.
Each $p_i\ge(1-1/(4l))\sigma$, so their intersection $C$ has measure between
$1/(2tl^r)$ and $1/(tl^r)$. The probability of exactly $r$ successes is at
least $\binom lr(2l)^{-r}(1-2/l)^{l-r}$, bounded below in terms of $r$.
Omit $r$ successful coordinates and average through the largest chosen index.
The average of $\ind_C$ is $\law(C)/\prod_{i\in T}p_i\ge2^{-r-1}/t$.
This proves \eqref{single}, with all denominators at least $2^{l-r}$.

This completes Theorem~\ref{all} and the case $\hb=0$ of
Theorem~\ref{th:blocks}, since $d_i=1$ is a proper substitution.

\subsection{Unbounded exponents in blocks}
Let $h=\hb\ge1$, set $m_*=rh+1$ and let $L$ be a large integer.
Choose $r$ arbitrarily late blocks, each containing at least $h$
distinct primes with exponents at least $L$. This is possible
because $f_{i,h}$ is unbounded on every tail. For each of the
chosen $rh$ prime powers take the lowest $L$ digits in its prime
base in order of increasing significance. These are $rh$ independent
chains of $L$ uniform digits. Immediately after the last chosen
block take $L$ more blocks. Their full residues, read from right
to left, form the last chain. Use the product representation of
Section~\ref{sec:arithmetic} up to the end of this last chain.
By pairwise coprimality the smallest prime factor tends to infinity.
We can therefore ensure all the alphabet sizes exceed $10m_* L^2$.

On each digit or residue of alphabet size $a$ take an event of
probability $\lfloor a/2\rfloor/a$, called success. For any prescribed
subset of $v$ positions, the probability of success at all those
positions lies between $2^{-v}(1-1/(10m_*L^2))^{m_*L}$ and $2^{-v}$.
Let $C$ require every position to succeed.
For any vector $(s_1,\ldots,s_{m_*})$ with $1\le s_j<L$ we
can retain the first $s_j$ trials in each chain and average the
remaining trials. Indeed in a prime power $p_i^e$ take the divisor
$p_i^{e-s_j}$ as its part of the substituted block. The subgroup
of that order fixes exactly the $s_j$ least significant digits.
Keep the other prime powers unchanged. For the last chain move
the common prefix endpoint to leave exactly $s_{m_*}$ trials
to its right.

Where the number of initial successes in each chain is exactly
$s_j$, the resulting average of $\ind_C$ is at least
$c2^{-m_*L+\sum_j s_j}$. The events for different vectors are
disjoint and have probabilities comparable to $2^{-\sum_j s_j}$.
For $p'$ large take $L=\lfloor p'\rfloor$. The ratio of the
$p$th powers of the output and input norms is at least
$$
 c\sum_{1\le s_1,\ldots,s_{m_*}<L}
        2^{-(p-1)(m_*L-\sum_j s_j)}\gtrsim L^{m_*}.
$$
Taking $p$th roots preserves the order since $(p')^{m_*/p'}$
is bounded. For bounded $p'$ test on constants.

For \eqref{eq:example} choose $2^L\le t<2^{L+1}$ and restrict
to $\sum_j(L-s_j)=L$. There are $\binom{L-1}{m_*-1}$ such vectors.
It follows that $tM_{\cN_r}\ind_C\ge c$ on a set of probability
at least $b=c_1 L^{m_*-1}2^{-(m_*-1)L}$.
Take $\lceil1/b\rceil$ independent uniform translates of $C$.
By translation invariance the expected size of the union of the
translated success regions is at least $1-e^{-1}$.
Fix translations attaining at least this measure. The union $C_t$
of the translated input sets has measure at most
$C_1 2^{-m_*L}/b$, as required.

We may leave the first $L$ blocks unchanged by choosing the exceptional
blocks after them. Thus
the denominators in \eqref{eq:example} tend to infinity, completing
Theorem~\ref{th:blocks}.

\subsection{Paths in rooted trees}
\begin{proof}[Proof of Theorem~\ref{trees}]
For the upper bound, group the cylinders by the lengths of the
individual paths and by the order of their labels. Within a class
the position of every depth of every path is fixed.
In a moment pattern the partition for a child refines that for
its parent, since its label determines its parent. Write $P_h(q)$
for the number of chains of $h$ successively refining partitions
of $[q]$, allowing equality. Shorter chains can be extended by
repetition, with a single possible pattern for the empty path.
It follows that $P_H(q)\le\prod_j P_{h_j}(q)$.

The exponential generating functions satisfy
$$
 E_h(z)=\sum_{q\ge0}P_h(q)\frac{z^q}{q!},\quad
 E_0(z)=e^z,\quad E_h(z)=\exp(E_{h-1}(z)-1).
$$
Indeed, partition once and then refine independently on each block.
For large $q$ take $z=(\log_h q)/2$. Since $E_{h-1}(z)\le q$ by
comparison with the $h$-fold exponential, we get
$P_h(q)^{1/q}\lesssim_h q/\log_h q$.
Equations \eqref{patterns} and \eqref{eq:dec} give \eqref{eq:moment} with
the stated $B$.

For the converse set $u=(\log t)/a$ and consider a single tree
of height $h$. We choose branching numbers $n_i$ at levels $i=1,\ldots,h$,
and probabilities $\sigma_i\in[1/n_i,2/n_i]$ such that, writing
$D_i=\prod_{j\le i}n_j$ and $D=D_h$,
\begin{equation}\label{tune}
 D\sim \ba_h(u),\quad \prod_{i=1}^h\sigma_i^{D_i}=e^{-u}/D .
\end{equation}
For $2\le i\le h$ set $n_i=\lceil\log_{i-1}u\rceil$.
Write $Q=\prod_{i=2}^h n_i$ and choose $n_1$ as the least integer
$n\ge2$ for which
$$
 J(n)=\sum_{i=1}^h D_i\log n_i-\log D\ge u,
 \quad n_1=n.
$$
The function $J$ increases and $J(n)=(1+o(1))nQ\log_h u$ uniformly for
$n$ between half and twice $u/(Q\log_h u)$. For $h\ge2$ the last
level gives the leading term, since after division by $nQ$ each
earlier term is bounded by $\log n_i/n_{i+1}=O(1)$. For $h=1$
use $\log n=(1+o(1))\log u$. Thus $D=(1+o(1))u/\log_h u$.
Indeed $J(n)=n\log n+cn-\log(nQ)$ for a nonnegative $c$ independent
of $n$ and of order at most $O_h(Q\log_h u)$. The last increment of $J$ is $O_h(Q\log_h u+\log u)=o(D)$.
Take $\sigma_i=1/n_i$ except for the last probability, which we
multiply by $\exp((J(n_1)-u)/D)$. This gives \eqref{tune}.

We can realize the branching numbers using arbitrarily late indices.
Indeed take a sufficiently large complete subtree and discard at its
root all branches meeting any prescribed finite set of labels.
As $b_i\to\infty$, rounding the probabilities down to multiples of
the individual atom masses can therefore retain at least half of the
product in \eqref{tune} and at least $1/(2n_i)$ at each vertex. In fact,
for $V=\sum_i D_i$ vertices, take all moduli at least $4V\max_i n_i$.
Each rounding retains a proportion at least $1-1/(4V)$.
Use independent events on the chosen vertices. A successful path
to full depth occurs with probability bounded below in terms of $h$.
If a child has probability at least $c$ of continuation below it,
the probability of some successful child with continuation is at least
$1-(1-c/(2n_i))^{n_i}\ge1-e^{-c/2}$. Start at the leaves with $c=1$.

Repeat independently in all the trees and let $D_*$ be the product
of the resulting $D$'s. Then $D_*\sim B(\log t)$. Let $C$ require
success at every chosen vertex, so $\law(C)\sim 1/(tD_*)$.
With probability bounded below there is a successful full path in
each tree. The product of probabilities along these paths is at most
$2^{\sum h_j}/D_*$. Omitting the paths from the prefix through the
largest chosen label proves \eqref{single}. The number of retained
factors tends to infinity. Section~\ref{sec:append} now applies.
\end{proof}

\section{Edge restrictions}\label{sec:graph}
\subsection{Superlinear edge growth}
Assume $e_G(n)\le A n^\alpha$, $1<\alpha\le2$. In the class with two
omissions, fix the original variables $X=x$ after decoupling.
For $i<j$ let $w_{ij}(z,z')$ be the sum of $\ind_{Q_A}(z,z')$ over
$A\in\mathcal H(x)$ with $T_A=\{i,j\}$. Thus the decoupled sum is
$$
 Z=\sum_{i<j,\ ij\in G} w_{ij}(X_i^{(1)},X_j^{(2)}),
$$
where we suppress $x$ in the kernels. By \eqref{anch}, the kernels lie
in $[0,2]$, the total mean is $m_H(x)\le2$, and in each row the sum
of the means conditional on the row variable is at most two. The
corresponding statement holds for each column.

On left and right copies of the indices include edge $(i,j)$ with
conditional probability $w_{ij}/2$ using a separate independent
uniform variable for each potential edge. Write $W$ for the number
of included edges and $\mu=\E W=m_H(x)/2\le1$.
By Jensen, $\E Z^q\le2^q\E W^q$. Every $s$ vertices in this bipartite
graph induce at most $A s^\alpha$ edges, since projection to the
original graph is injective on edges.

\begin{lemma}\label{mtail}
For all integers $h\ge2$,
$$
 \law(W>C_0 h^\alpha)\le C\mu\exp(-c h\log(2+h))
$$
with constants depending only on $A,\alpha$.
\end{lemma}
\begin{proof}
Edges of a fixed matching use disjoint random variables. The sum
over all matchings of size $l$ of the probabilities of their presence
is at most $\mu^l/l!$. In particular matchings of size $h$ have
the desired bound since $\mu\le1$ and $h!\ge(h/e)^h$.

If the largest matching has size $1\le l<h$, its $2l$ endpoints
meet every included edge. Fix a potential matching of this size with
endpoint set $U$. Condition only on its endpoint variables and its own
uniform variables, and consider data for which the matching is present.
We do not condition on maximality. For each $v\notin U$ let $Y_v$ count
its included edges to $U$. Under this conditioning the $Y_v$ are
independent and the sum of their conditional means is at most $2l$
by the row and column bounds.

The $h$ largest $Y_v$ sum to at most $A(3h)^\alpha$ by the induced
edge bound, padding by zeros if needed. Every remaining $Y_v$ is
at most $D=A3^\alpha h^{\alpha-1}$. Consequently
$$
 \sum_{v\notin U} Y_v\le A(3h)^\alpha+\sum_{v\notin U}\min(Y_v,D).
$$
By independence and $e^{tu}\le1+(e^t-1)u$ on $0\le u\le1$, the
conditional probability that the last sum exceeds $hD$ is at most
$$
 \exp\left(-th+(e^t-1)2h/D\right),\quad t>0.
$$
Taking $t=\log(D/2)$ for large $h$ gives the required exponential
factor, since the exponent is at most
$-(\alpha-1)h\log h+O_{A,\alpha}(h)$.

On the event that the matching covers all edges, the only additional
edges are internal to $U$, at most $A(2h)^\alpha$ in number. Thus a
large count together with this covering property forces the exceptional
event just estimated. Multiply by the probability of presence of the
fixed matching and sum over all matchings of sizes $1\le l<h$.
The cost is at most $e^\mu-1\le2\mu$. For bounded $h$ use
$\law(W>0)\le\mu$.
\end{proof}

Set $h_0=\max(2,\lceil q/\log(e+q)\rceil)$.
Split at the thresholds $C_0(2^j h_0)^\alpha$, $j\ge0$.
Below the first threshold use $\law(W>0)\le\mu$.
Above it Lemma~\ref{mtail} gives
$$
 \E W^q\le C\mu(C_0 h_0^\alpha)^q
 \left(1+\sum_{j\ge0}2^{(j+1)\alpha q}\exp(-c'2^j q)\right).
$$
Here $h_0\log(2+h_0)\gtrsim q$. The sum is bounded by
$(\sum_{j\ge0}2^{(j+1)\alpha}e^{-c'2^j})^q$.
This proves \eqref{eq:moment} with $B=\ba_1^\alpha$ after integration in $x$
and \eqref{eq:dec}. Any classes of size zero or one satisfy this bound
by the unrestricted estimate. This gives the upper estimates in
Theorem~\ref{graph}\textup{(i)}.

\subsection{Dense subgraphs at every scale}
Suppose also $e_G(n)\ge c n^\alpha$ for large $n$.
In a subgraph on at most $n$ vertices, at most $C n l^{\alpha-1}$
edges meet any specified $l$ vertices, $1\le l\le n$. Indeed divide
the other vertices into groups of size at most $l$ and join each group
to the specified vertices for purposes of counting induced edges.

Start with at least $c n^\alpha$ edges and delete the
$\lfloor\delta n\rfloor$ highest degree vertices for small fixed
$\delta>0$. Also delete every vertex with $b_i<4n$. There are
$o(n)$ such indices in total, since their distinct prime divisors
supply one different prime per index and $\pi(4n)=o(n)$, where $\pi$
counts primes. For the latter estimate, excluding multiples of fixed primes
$p\le R$ bounds the upper density of primes by $\prod_{p\le R}(1-1/p)$.
Its reciprocal dominates $\sum_{j\le R}1/j$ by expansion into geometric series.
The initial graph has at least $(c/A)^{1/\alpha}n$ vertices. With $\delta$
small enough the preceding estimate for at most $2\delta n$ deleted vertices
leaves at least $c n^\alpha/2$ edges for large $n$.
The remaining maximum degree is $O_\delta(n^{\alpha-1})$ by the
sum of the original degrees. Pad to exactly $n$ vertices by adding
unused indices with $b_i\ge4n$, ignoring their incident edges.

Choose $n$ least with $n^{\alpha(n-2)/2}\ge t$, so
$n\sim \ba_1(\log t)$. Set
$$
 u=(t n^\alpha)^{-1/n},\quad n^{-\alpha/2}\le u\lesssim n^{-\alpha/2}.
$$
The upper estimate follows by using the failure at $n-1$. Take
independent coordinate events with probabilities $p_i$ obtained by
rounding $b_i u$ up or down and dividing by $b_i$. Because $u\ge1/n$,
both choices are comparable to $u$. Start with all rounded down,
switching one at a time until the product first reaches $u^n$.
Since $b_i u\ge4$, each adjustment costs at most a factor $5/4$.
At the first crossing only the final adjustment can cause any excess.
Hence the intersection $C$ has probability in $[u^n,5u^n/4]$.

Let $V$ count the retained edges on which both events occur.
Disjoint pairs give independent contributions. Counting adjacent pairs
by the degree bound gives
$$
 \E V\sim n^\alpha u^2\sim1,\quad
 \E V^2\lesssim 1+n^{2\alpha-1}u^3\lesssim1
$$
since the sum of squared degrees is $O(n^{2\alpha-1})$ and
$n^{2\alpha-1}u^3\lesssim n^{\alpha/2-1}\le1$. Thus $\law(V>0)\gtrsim1$ by Cauchy--Schwarz.
Omit the endpoints of a successful edge from the prefix containing
the chosen indices. The average of $\ind_C$ is then comparable to
$\law(C)/u^2\sim 1/t$. This proves \eqref{single}, as the prefix
contains at least $n$ indices. The padding did not require any
information about the location of dense subgraphs in the sequence.

\subsection{Realization of the exponents}
For $\alpha=2$ take disjoint complete graphs of unbounded order.
If $1<\alpha<2$, take on $n$ vertices independent edges of probability
$n^{\alpha-2}$. With probability tending to one the number of edges
is at least $n^\alpha/5$ by the variance bound. The probability that
a particular $k$-set induces at least $A k^\alpha$ edges is at most
$$
 \left[\frac{e}{2A}(k/n)^{2-\alpha}\right]^{A k^\alpha}.
$$
Indeed take the union over choices of $\lceil A k^\alpha\rceil$ edges.
Multiply by $(en/k)^k$ and take $A$ so large that
$A(2-\alpha)>2$ and $A\log(2A/e)>3$. The result is at most
$e^{-2k}(k/n)^k$, whose sum tends to zero. Take the disjoint union of
one such graph for every sufficiently large $n$. The upper estimate
follows from $\sum k_i^\alpha\le(\sum k_i)^\alpha$, proving the final
existence assertion in Theorem~\ref{graph}\textup{(i)}.

\subsection{Linear growth}
Suppose $e_G(n)\le A n$. On each finite truncation one can orient the
edges with outdegree at most $\lfloor 2A\rfloor$ by repeatedly removing
a vertex of degree at most $2A$ and directing its edges toward the
remaining vertices. Group the edges by the ordinal number of each
edge among the outgoing edges from its source and by the order of
its endpoints. Within a group the source determines the target.
The partition for the source therefore refines that for the target,
giving at most $P_2(q)$ patterns. The tree moment argument gives
the upper bound with $B=\ba_2$. The orientation may depend on the
finite truncation.

If degrees remain unbounded outside every finite set, for each $m$
one can choose $m$ disjoint stars with $m$ leaves each, avoiding all
previously used vertices at every choice. Continuing over all $m$
gives a tree of height two by adding one unlabelled root above their
centres. Its full paths are edges of $G$ after dropping the root.
Theorem~\ref{trees} gives sharpness.

Otherwise a finite set meets all edges except those of a bounded
degree graph. Split the incident edges into finitely many stars,
and greedily colour the other edges with finitely many colours so
each colour is a matching. In a matching both partitions agree,
and in a star one is fixed after grouping by endpoint order. This
gives the upper bound with $B=\ba_1$. Some class is infinite.
For an infinite star use the one-omission example on its leaves and
always omit the centre as well. For an infinite matching use one
endpoint per edge in that example, always omitting its partner with it.
The event $C$ ignores the extra omitted coordinate and we choose the
prefix to contain all partners. Thus \eqref{single} still holds.
This proves Theorem~\ref{graph}\textup{(ii)}.

\appendix
\section{Two finite martingale estimates}\label{app}

We include proofs to specify the uniformity needed in Sections~\ref{sec:product}
and~\ref{sec:select}. In particular, the decoupling constant must be independent
of the order of the moment.

\subsection{Weighted martingale transforms}

Let $(\cF_t)_{t=0}^L$ be an increasing filtration of partitions of a finite
probability space, ending with the full field. Write $E_t$ for its expectations
and $M_0 g=\max_{0\le t\le L}E_t|g|$. For any $b>1$, subdivision according to the
first time the average exceeds $\lambda$ gives
$\lambda\law(M_0g>\lambda)\le\int_{\{M_0g>\lambda\}}|g|$.
Integration against $b\lambda^{b-2}\,d\lambda$ and H\"older give Doob's inequality
$\|M_0g\|_b\le b'\|g\|_b$. This also applies to a change of the underlying
probability measure.

The next estimate is a special case of the nonhomogeneous martingale multiplier
theorem of Thiele, Treil and Volberg \cite{TTV}. Their $A_2$ bound is linear
in $\sup_I\langle w\rangle_I\langle w^{-1}\rangle_I$. We only require a bound
under a pointwise assumption on the averages of $w$.

\begin{lemma}\label{lem:weight}
Let $w>0$ satisfy $M_0 w\le K w$. For $|\epsilon_t|\le1$ constant on each
atom of $\cF_{t-1}$, one has
$$
 \left\|\sum_{t=1}^L\epsilon_t(E_t-E_{t-1})g\right\|_{L^2(w)}
 \lesssim K^2\|g\|_{L^2(w)}.
$$
\end{lemma}
\begin{proof}
Write $w(I)=\int_I w$, $w_I=w(I)/|I|$, and denote unweighted and weighted
averages by $\langle\cdot\rangle_I$ and $\langle\cdot\rangle_{I,w}$.
Starting with the atoms at time zero, select below each selected atom $I$
the first descendants $J$ for which $w_J>2w_I$. Call them $\mathcal C(I)$
and write $E_I=I\setminus\bigcup_{J\in\mathcal C(I)}J$. These remainders are
disjoint, $|E_I|\ge |I|/2$ and $w(E_I)\ge w(I)/(2K)$, since $w\ge w_I/K$ on $I$.
If $\mathcal P$ is the collection of selected atoms, weighted Doob gives
\begin{equation}\label{eq:embed}
 \sum_{I\in\mathcal P} w(I)\langle |v|\rangle_{I,w}^2
 \le 2K\int (\max_t E_t^w|v|)^2 w
 \le 8K\|v\|_{L^2(w)}^2,
\end{equation}
where $E_t^w$ denotes conditional expectation for the normalized measure with density proportional to $w$.

For $I$ selected at time $s$, let $T^I_t$ be the partial transform over
$s<u\le t$ on $I$, starting at zero. Set
$$
 Z_I=\max_{s\le t\le L}|T^I_t|+\max_{s\le t\le L} E_t|g|
 \quad\text{on }I .
$$
Here the transform acts on $g$. Orthogonality of the differences and the
$L^2$ maximal inequality on $I$ give $\int_I Z_I^2\le16\int_I|g|^2$.
Stop this transform on reaching a member of $\mathcal C(I)$, including the
difference at the stopping time, or at time $L$ if there is no stop.
The sum of the stopped transforms over $I\in\mathcal P$ is the full transform.
On $E_I$ their respective terms are bounded by $Z_I$ and $w\le2w_I$.
On $J\in\mathcal C(I)$ reached at $u$, the term is constant, bounded in
absolute value by
$$
 a_J+\langle |g|\rangle_J,\quad
 a_J=(|T^I_{u-1}|+E_{u-1}|g|)|_J .
$$

We have $\sum_{J\in\mathcal C(I)}w(J)a_J^2\le2w_I\int_I Z_I^2$.
Indeed, if $a_J>\lambda$, the expression $|T^I_t|+E_t|g|$ first exceeds
$\lambda$ strictly before reaching $J$. The atoms of first exceedance
before a stop are disjoint, have average weight at most $2w_I$ and lie in
$\{Z_I>\lambda\}$. Hence
$$
 \sum_{J\in\mathcal C(I):\,a_J>\lambda}w(J)
 \le 2w_I|\{x\in I: Z_I(x)>\lambda\}|.
$$
Integrating against $2\lambda\,d\lambda$ proves the bound. Also
$$
 \sum_{I\in\mathcal P}w_I\int_I Z_I^2
 \lesssim\int |g|^2\sum_{I\in\mathcal P}w_I\ind_I
 \le 2K\|g\|_{L^2(w)}^2,
$$
since the selected averages grow geometrically along each branch.
This controls the terms on the disjoint remainders. Pair the terms on the
stopping children with $|v|w$. Cauchy--Schwarz and \eqref{eq:embed} bound
$\sum_J w(J)a_J\langle |v|\rangle_{J,w}$, summed over all children, by
$CK\|g\|_{L^2(w)}\|v\|_{L^2(w)}$. For the last term use
$\langle |g|\rangle_J\le K\langle |g|\rangle_{J,w}$ and \eqref{eq:embed}
on both functions. The resulting bound is $8K^2\|g\|_{L^2(w)}\|v\|_{L^2(w)}$,
as needed.
\end{proof}

\subsection{Decoupling of positive sums}

We give the nonnegative case of the tangent sequence inequality of
Hitczenko \cite{Hi}, in the formulation of Hitczenko and Montgomery-Smith
\cite{HM}. We allow an initial field with nontrivial information. One can also
start with a trivial field and add a zero term when this information is revealed. The proof uses a stopping time and a conditional exponential estimate.

\begin{lemma}\label{lem:dec}
Suppose $(Y_i)$ and $(Y'_i)$ are finite nonnegative adapted sequences for
an increasing filtration $(\cF_i)_{i=0}^N$. At each $i$ the two conditional
laws given $\cF_{i-1}$ agree. Assume that given a sigma field $\mathcal G$,
the $Y'_i$ are conditionally independent and the law of each $Y'_i$ given
$\mathcal G$ equals its law given $\cF_{i-1}$. For $1\le q<\infty$,
$$
 \left\|\sum_iY_i\right\|_q\le C\left\|\sum_iY'_i\right\|_q
$$
with an absolute constant $C$.
\end{lemma}
\begin{proof}
Write $S=\sum_iY_i$, $S'=\sum_iY'_i$, $D=(\E[(S')^q\mid\mathcal G])^{1/q}$.
It suffices to treat bounded variables, by truncating both sequences at
the same height and using monotone convergence. Fix $u>0$ and set
$U_i=\min(Y_i/u,1)$, $U'_i=\min(Y'_i/u,1)$. On $\{D\le u\}$, for each
integer $k\ge1$,
$$
 \law\left(\sum_iU'_i>3k\ \middle|\ \mathcal G\right)\le 2^{-qk}.
$$
Indeed, any remaining sum has conditional probability at most $2^{-q}$
of exceeding two by Markov's inequality. At the first crossing of two
the partial sum is at most three. Conditioning on the crossing index,
the unused variables keep their conditional laws by independence.
Induction proves the estimate.

Choose $c=(\log 2)/6$ and $C_0=(1-2^{-1/2})^{-1}$. Splitting into intervals
of length three gives, on $\{D\le u\}$,
$$
 \prod_i d_i
 =\E\left[\exp\left(cq\sum_i U'_i\right)\ \middle|\ \mathcal G\right]
 \le C_0 e^{3cq},\quad
 d_i=\E[e^{cqU_i}\mid\cF_{i-1}].
$$
The identity uses both assumptions on the conditional laws.
Since $d_i\ge1$, the same upper bound holds for the product over any suffix.
Let $\tau$ be the first time the partial sums of $Y_i$ exceed $u$, with
$\tau=\infty$ if they never do. On the event
$$
 S>Au,\quad \max_i Y_i\le u,\quad D\le u,\quad A>5,
$$
one has $\tau<\infty$ and $\sum_{i>\tau}U_i>A-2$. Thus
$\prod_{i>\tau}(e^{cqU_i}/d_i)\ge C_0^{-1}e^{cq(A-5)}$, by the bound for suffixes.
For each deterministic $j$ the product over $i>j$
has conditional mean one given $\cF_j$, by successive conditioning.
Multiply by $\ind_{\{\tau=j\}}$, integrate and
sum over $j$.
Consequently
$$
 \law(S>Au)\le\law(\max_i Y_i>u)+\law(D>u)
       +C_0 e^{-cq(A-5)}\law(S>u).
$$
Integrating against $qu^{q-1}\,du$, use
$\E\max_i Y_i^q\le\sum_i\E(Y'_i)^q\le\E(S')^q$ and $\E D^q=\E(S')^q$.
Fix $A$ so large that $C_0(A e^{-c(A-5)})^q\le1/2$ for all $q\ge1$.
After absorption, $\|S\|_q\le 4A\|S'\|_q$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}